\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,graphicx,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={From local fits to a shared map},
pdfsubject={Stability, missing orientations and the limits of population summaries}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\sign}{\operatorname{sign}}
\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries From local fits to a shared map\par}
\vspace{.44em}
{\large Stability, missing orientations and the limits of population summaries\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\vspace{.3em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
Two representations may align closely on every small batch yet admit no accurate global orthogonal map. We study worst-case batches, random batches and missing signs. For paired unit vectors the uniform error bound becomes linear above dimension $d$. The factor stays bounded across dimensions precisely when oversampling stays bounded away from one. At $d$ rows with $d\ge3$, the small-error coefficient of the square-root law is of order $d^{-1/2}$. For random batches, even complete marginals and all joint moments through degree $m$ leave worst-case absolute ambiguity of order $1/m$ across dimensions and batch sizes. This persists at maximum population error. For one batch we separate coverage from residual variation and prove a matching cost for discarded directions, even for estimators given both marginals. On paired language-model features, refitting at 64 examples hid 91\% of the catalogue loss on average. With missing orientations, reliable comparisons extend a coverage guarantee to small nonzero projector errors.

\end{abstract}

\section{Which transformation did the batch test?}

Suppose one wants to connect the hidden states of two networks with a single orthogonal map. A diagnostic aligns them on many small batches and reports the optimized residuals. If every batch can pick a different transformation, how much of the global error will be visible? The same issue arises when a shared linear computation is tested on short lists of requests. Even a complete list of the two sets of possible states omits the rule that pairs them.

Three ways to pose this question have different answers.
\begin{enumerate}
\item \emph{Worst batch.} If every $k$-element subset admits its own fit, how accurately can a single map fit every row?
\item \emph{Random batch.} How small can the expected empirical optimum be relative to the population optimum? Which summaries determine this ratio?
\item \emph{Missing orientation.} Suppose the apparatus reports only a rank-one projector for each vector. Can all the local observations be indistinguishable from perfect alignment and still defeat one shared map on most rows?
\end{enumerate}
Our answers compare the same pairs throughout. Changing the pairing changes the problem even when it preserves both marginal catalogues and the cross-covariance. Theorems~\ref{th:curvemarginals} and \ref{th:smooth} show that no finite list of preselected smooth averages resolves the relative error in general. Theorem~\ref{prop:positive} identifies a positive regime through the leverage of the input directions.

\smallhead{Setup.}
Rows $(x_i,y_i)$ consist of two real unit vectors in $\R^d$. Throughout we allow reflections. Unless stated otherwise a fit is orthogonal. For a finite list, repetitions allowed, put
\[
 u_k=\max_{1\le |A|\le k}\ \min_{Q\in O(d)}\ 
       \max_{i\in A}\|Qx_i-y_i\|,\qquad u_\infty=\min_{Q\in O(d)}\max_i\|Qx_i-y_i\|.
\]
The maximum is over nonempty subsets of row indices. For any probability law on finitely many such pairs, define
\begin{equation}\label{eq:population}
 L=\min_{Q\in O(d)}\E\|Qx-y\|^2,\qquad
 L_k=\E\min_{Q\in O(d)}\frac1k\sum_{i=1}^k\|Qx_i-y_i\|^2 ,
\end{equation}
where the rows in the second expression are iid with replacement. Thus $L_k\le u_k^2$ for any weights on a fixed list. We will also consider line observations $(xx^\T,yy^\T)$, in which case matching means equality up to a separate sign per row.

\section*{What a local fit tells us}
All three questions depend on the same paired Gram information. The answer changes with the sampling rule and the availability of signs.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->,graytext] (0,0)--(13.4,0);
\foreach \xx/\ll in {0.7/2,3.1/{\log d},6.6/d,8.6/{d+1},11.6/{2d}}
{\draw[graytext] (\xx,0.10)--(\xx,-.08) node[below] {$\ll$};
 \draw[graytext!22] (\xx,.14)--(\xx,3.95);}
\node[right,graytext,scale=.9] at (12,-.34) {rows $k$};
\node[anchor=west,text=navy,font=\small\bfseries] at (0,3.95) {Uniform error};
\draw[clay,line width=1.5pt] (.7,3.5)--(6.6,3.5);
\draw[pine,line width=1.5pt] (8.6,3.5)--(13.2,3.5);
\node[clay] at (3.65,3.16){Square-root obstruction};
\node[pine] at (10.85,3.16){Linear at fixed $d$};
\node[anchor=west,text=navy,font=\small\bfseries] at (0,2.56) {A random batch};
\draw[navy!75,line width=1.5pt] (.7,2.13)--(13.2,2.13);
\draw[pine,line width=1.2pt] (5.0,1.98)--(5.0,2.28);
\draw[pine,line width=1.2pt] (9.75,1.98)--(9.75,2.28);
\node[navy] at (3.9,1.77){Coverage $\Lambda_\gamma \log d_\gamma$};
\node[navy] at (10.05,1.77){Residual concentration};
\node[anchor=west,text=navy,font=\small\bfseries] at (0,1.17) {Lines with exact local fits};
\draw[clay,line width=1.5pt] (.7,.80)--(3.1,.80);
\draw[navy,line width=1.5pt] (3.1,.80)--(6.6,.80);
\draw[pine,line width=1.5pt] (6.6,.80)--(13.2,.80);
\node[clay] at (1.85,.44){Can vanish};
\node[navy] at (4.85,.44){Growing coverage};
\node[pine] at (9.90,.44){One exact fit};
\end{tikzpicture}
\end{center}
{\footnotesize\color{graytext}Schematic for $d\ge3$, with the gap from $d$ to $d+1$ enlarged. Random-batch markers depend on the law and can move in either direction. Neither marker alone gives a guarantee. The confidence, error tolerance and spectral tail enter Theorem~\ref{th:ridge}.\par}
\medskip
\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.21\linewidth}p{.53\linewidth}p{.18\linewidth}@{}}
\toprule
\textbf{Information}&\textbf{What follows}&\textbf{Result}\\ \midrule
Size $d$ ($d\ge3$)&Worst global error has small-error coefficient of order $1/\sqrt d$ multiplying $\sqrt{u_d}$, taking the error limit first.&Theorem~\ref{th:boundary}\\
All subsets above $d$&A fixed proportional surplus suffices for a dimension-free linear factor. A sublinear surplus cannot suffice uniformly.&Section~\ref{sec:windowlower}\\
Mean fitted error&The population loss is bounded above by inverting a lower bound on $L_k$. A spectrum can improve the certificate.&Section~\ref{sec:inversecert}\\
Marginals and moments&The largest absolute ambiguity across dimensions and batch sizes has order $1/m$ at moment degree $m$.&Theorem~\ref{th:macro}\\
One random batch&Coverage and residuals give separate terms. The cost of weak directions persists for any estimator.&Section~\ref{sec:ridge}\\
Two frozen encoders&Deleting the highest leverage rows increased maximum leverage and left the empirical threshold unchanged.&Section~\ref{sec:paired}\\
Noisy lines, $k\ge3$&When local squared projector error is $o(1/d)$, the guaranteed mass has a score tending to one.&Theorem~\ref{th:noisyline}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\begin{theorem}[Uniform vector stability]\label{th:uniform}
For $k\ge2$,
\[
 u_\infty\le 2\left(\frac{2d+k-2}{k-1}\right)^{1/4}\sqrt{u_k}.
\]
For some absolute $c,c'>0$, every sufficiently large $d$, $2\le k\le cd$, and $0<\eta\le c\sqrt{k/d}$ there are lists with $u_k\le\eta$ but $u_\infty\ge c'(d/k)^{1/4}\sqrt\eta$.

For $d\ge3$ there are examples with $u_d\le\eta$ and $u_\infty\ge c_d\sqrt\eta$ for all sufficiently small $\eta>0$, with $c_d>0$. In contrast,
\[
 u_\infty\le\min\{2\sqrt d,10k/(k-d)\}u_k\quad(k>d),\qquad u_\infty\le3\sqrt2\,u_{8d}.
\]
\end{theorem}

The transition concerns the exponent at fixed dimension. We do not determine the optimal linear constant immediately above $d$. Two close but distinct input rows with the same target give $u_\infty=u_k>0$ arbitrarily small for $k\ge2$, so no exponent greater than one works.

\begin{theorem}[Coverage of lines]\label{th:line}
Consider finite weighted lists of unit pairs with total weight one, such that every subset of at most $k$ rows has a perfect orthogonal line fit. For $3\le k<d$ put $\tau=\log(ed/k)/k$. Take the worst such list and maximize the weight with $|y_i^\T T x_i|\ge h$ at any fixed $\sqrt3/2<h\le1$ over linear contractions $T$. The resulting infimum $F_h(d,k)$ satisfies
\[
 e^{-C\tau}\le F_h(d,k)\le e^{-c\tau}
\]
for absolute $0<c<C$. In the lower guarantee a single orthogonal map achieves exact agreement up to signs on that mass. For $k\ge d$, $k\ge 3$, a single orthogonal map works everywhere. In the examples giving the upper bound for $3\le k\le d/4$ the two marginal catalogues can even be identical.
\end{theorem}

For example, at fixed $k\ge3$, the guaranteed fraction on lines can tend to zero as a power of $d$. At $k$ much larger than $\log d$ the loss in coverage is of order $\log(ed/k)/k$ until the exact threshold. Every local fit in the hard examples gives the full local set of attainable absolute scores of the identity pairing. If $Q_Ax_i=\pm y_i$ on $A$, substitute $Q_A^\T T$ for $T$. Thus even allowing the observer all local scores separately cannot expose the obstruction.

\subsection{Connections to prior work}

The orthogonal minimization in \eqref{eq:population} is the classical Procrustes problem \cite{schon}. Local comparisons appear in manifold learning \cite{local}. Perturbation theory often uses the conditioning of one configuration \cite{arias}. Here no singular value is bounded below. Our linear estimate at $8d$ is a direct application of spectral sparsification \cite{bss}. Preserving a particular optimizer by a weighted coreset \cite{coreset} and preserving the value of the loss for all maps are distinct goals.

Pospisil et al.~\cite{shape} showed severe downward bias of empirical shape distances on finite samples, including high-dimensional examples and a moment method to improve estimation. Harvey et al.~\cite{harvey} connect representation and shape metrics through Bures geometry. We study a lower bound for the expected fitted cost itself. Its coefficient is attained asymptotically. We also exhibit two distributions indistinguishable by the full second moment and both complete marginals, whose \emph{relative} fitted-cost curves diverge.

The line problem uses the established cycle criterion of Chien and Waldron~\cite{chien}. Product invariants recur in quantum-state comparison \cite{quantum} and determinant learning \cite{dpp}. Deleting vertices to obtain a bipartite graph of large odd girth is a particularly close predecessor \cite{gkl}. We need a weighted signed version where the size parameter is ambient dimension, the number of rows can be much larger, and the obstruction must survive a fixed tolerance and arbitrary contractions. The exact signed line graph obstruction is also known \cite[Theorem 2.4]{belardo}. The exact weighted optimization for any fixed signed graph is closely related to fractional balanced coloring \cite{frac}. The upper examples combine graph and hypergraph constructions to cover different regimes.

\section{A lower bound for the expected fitted cost}

Let $z=(x^\T,y^\T)^\T$, $C=\E zz^\T$ and $J=\diag(I_d,-I_d)$. Define $S=C^{1/2}JC^{1/2}$ and write its entries in an eigenbasis of $C$ with eigenvalues $\lambda_i$. The zero eigenspace causes no problem. All entries of $S$ touching it vanish.

\begin{theorem}[Spectral and dimension bounds]\label{th:bound}
For $k\ge2$ the following bounds hold for every finite law of unit pairs.
\begin{equation}\label{eq:bounds}
 L_k\ \ge\ B_k:=\frac{k-1}{2}
 \sum_{i,j}\frac{S_{ij}^2}{2+(k-2)(\lambda_i+\lambda_j)/2}
 \ \ge\ D_k:=\frac{(k-1)L^2}{4(2d+k-2)} .
\end{equation}
Both constants are sharp in the sense of Proposition~\ref{prop:curvesigns}. The bounds concern an expectation over samples. They need not hold on a specific batch.
\end{theorem}

\begin{proof}
Use $X,Y$ with sample vectors as columns, and write $Z$ for their vertical concatenation. For a symmetric matrix $H$ supported on the range of $C$, set $M=C^{\dagger/2} H C^{\dagger/2}$, where the power denotes the inverse square root on that range and zero elsewhere. Form $W$ by taking $Z^\T M Z$ and setting the diagonal to zero. The sample Gram difference is $G=Z^\T JZ=X^\T X-Y^\T Y$. We claim
\begin{align}
 \E\tr(WG)&=k(k-1)\tr(HS), \label{eq:moment1}\\
 \E\|ZW\|_F^2&=k(k-1)\left[2\|H\|_F^2+(k-2)\tr(CH^2)\right].\label{eq:moment2}
\end{align}
Each off-diagonal summand of the first trace has expectation $\tr(MCJC)$. In column $j$ of $ZW$ we sum $z_i z_i^\T M z_j$ over $i\ne j$. The same-index terms of the squared norm have expectation $2\tr(MCMC)$ since $\|z_i\|^2=2$. The distinct-index terms have expectation $\E\|CMz_j\|^2=\tr(CH^2)$ by conditional independence. This is where setting the diagonal to zero avoids unknown higher moments.

Choose an empirical minimizer $Q$ separately on every sample. Symmetry gives
\[
 \tr(WG)=\langle QX-Y,(QX+Y)W\rangle_F,\qquad
 \|(QX+Y)W\|_F^2\le2\|ZW\|_F^2 .
\]
Cauchy--Schwarz in the joint space of matrices and samples, with $\E\|QX-Y\|_F^2=kL_k$, yields
\begin{equation}\label{eq:duality}
 L_k\ge\frac{k-1}2
 \frac{(\tr HS)^2}{2\|H\|_F^2+(k-2)\tr(CH^2)}
\end{equation}
for each nonzero $H$. In the eigenbasis of $C$ the denominator is the sum of the squares $H_{ij}^2$ weighted by $2+(k-2)(\lambda_i+\lambda_j)/2$. Choosing entries proportional to $S_{ij}$ divided by those weights proves the first bound. Equivalently, in this eigenbasis one can take $M_{ij}=J'_{ij}/[2+(k-2)(\lambda_i+\lambda_j)/2]$ with $J'$ the matrix of $J$ there. The choice on null directions is immaterial. If $S=0$ the first inequality is trivial.

For the second bound substitute $H=\sign S$ in the same variational expression. The denominator is at most $4d+2(k-2)$ since $\tr C=2$. It remains to see that $L\le\|S\|_*$. Form population matrices $X_0,Y_0$ with columns weighted by square roots of probabilities and put $G_x=X_0^\T X_0$, $G_y=Y_0^\T Y_0$. Polar decomposition of their vertical concatenation identifies the nonzero spectrum of $G_x-G_y$ with that of $S$. By the orthogonal Procrustes formula and the Powers--St\o rmer inequality \cite{powers},
\[
 L=2-2\|X_0Y_0^\T\|_*
 \le\|\sqrt{G_x}-\sqrt{G_y}\|_F^2
 \le\|G_x-G_y\|_*=\|S\|_* .
\]
For the first inequality the singular values of the product of the square roots give the same nuclear norm as $X_0Y_0^\T$ and bound its square-root product trace. For the second write $A=\sqrt{G_x}$, $B=\sqrt{G_y}$ and $D=A-B$. Test $A^2-B^2=AD+DB$ against $\sign D$. The result is $\tr |D|(A+B)\ge\tr D^2$ by looking at diagonal entries in the eigenbasis of $D$. This also settles $S=0$.
\end{proof}

\section{From expected costs to a single uniform fit}\label{sec:vector}

\begin{lemma}[Rounding one contraction]\label{lem:polar}
If $L\le b$ for every choice of probability weights on a fixed finite list, then $u_\infty\le\sqrt{2b}$.
\end{lemma}
\begin{proof}
Put $f_i(T)=2(1-y_i^\T T x_i)$. For any weights the weighted minimum of $f_i$ over contractions equals the orthogonal minimum by singular value decomposition of the weighted cross matrix. Apply the finite-dimensional minimax theorem to the simplex of weights and the compact convex set of contractions. There is one contraction $T$ with $f_i(T)\le b$ for all $i$. Write $T=QP$ with $Q$ orthogonal and $0\preceq P\preceq I$. The matrix $R=Q(2P-I)$ is another contraction. As $2T=Q+R$ we have
\[
 \|Qx_i-y_i\|^2=2(1-2y_i^\T Tx_i+y_i^\T R x_i)
        \le 4(1-y_i^\T T x_i)=2f_i(T).
\]
\end{proof}

Theorem~\ref{th:bound} with $L_k\le u_k^2$ yields
$L\le2\sqrt{(2d+k-2)/(k-1)}\,u_k$ for every weighting. Lemma~\ref{lem:polar} gives the first assertion of Theorem~\ref{th:uniform}. Notice that the square-root dependence has arisen even though each local transformation fits in the original norm.

\smallhead{A comparison via sparsification.}
Fix a weighting and write $r=\rank C\le2d$. Whiten the weighted stack on its range. The sparsifier of Batson, Spielman and Srivastava~\cite[Theorem 3.1]{bss} with any $s>1$ gives nonnegative weights on at most $\lceil sr\rceil$ rows. Undoing the whitening yields
\[
 C\preceq C'=\sum_i w_i z_i z_i^\T\preceq a_s^2 C,\qquad
 a_s=(\sqrt s+1)/(\sqrt s-1).
\]
Hence $\sum_iw_i\le a_s^2$ by taking traces. The original weighted loss of a local fit on these rows is bounded by its unnormalized loss for $C'$ by applying $(x,y)\mapsto Qx-y$ and taking traces. Thus $L\le a_s^2 u_{\lceil 2sd\rceil}^2$ for every weighting. Lemma~\ref{lem:polar} gives $u_\infty\le\sqrt2 a_s u_{\lceil 2sd\rceil}$, including the $8d$ assertion at $s=4$. The next argument works already for an input rank below the batch size.

\subsection{How many rows give a linear bound?}\label{sec:linearwindow}

\begin{theorem}[Linear window]\label{th:linearwindow}
If both spans have dimension at most $r$ and $k>r$, then
\[
 u_\infty\le \min\left\{2\sqrt r,\frac{10 k}{k-r}\right\}u_k .
\]
The second estimate requires only the input rank bound. In particular every fixed oversampling factor above $d$ suffices for a dimension-independent linear bound. The first estimate applies already at $k=d+1$.
\end{theorem}

We use a norm comparison for linear combinations of the rows. For $t=u_k$ put
\[
 \delta=\sup_{\|a\|_1\le1}
 \left|\left\|\sum_i a_i x_i\right\|-\left\|\sum_i a_i y_i\right\|\right|.
\]
For the two-sided comparison it is useful to note that the roles of input and output may be interchanged. In either direction the excess of the second norm over the first is attained on at most one more row than the rank of the \emph{first} configuration. Indeed, fix the first sum and maximize a supporting linear functional of the second sum on this slice of the unit $\ell_1$ ball. Splitting coefficients into positive and negative parts gives a linear program with at most rank plus one independent constraints, counting the budget and its slack. A basic feasible solution suffices.

\begin{lemma}[Norm profiles]\label{lem:profiles}
For arbitrary probability weights $p_i$, write $X,Y$ for matrices with columns $\sqrt{p_i}x_i,\sqrt{p_i}y_i$. For any two matrices $U,V$ with equally many columns and rows, their squared Procrustes cost satisfies
\[
 \min_Q\|QU-V\|_F^2
 \le \rank\begin{pmatrix}U\\V\end{pmatrix}
 \sup_{\|a\|=1}\big(\|Ua\|-\|Va\|\big)^2 .
\]
In particular $L\le 2d\delta^2$ when $U=X,V=Y$.
\end{lemma}
\begin{proof}
Rotate $U$ to its optimal orientation, so $UV^\T$ is symmetric positive semidefinite, and set $A=(U+V)/2$, $B=(U-V)/2$. Then $AA^\T\succeq BB^\T$ and $AB^\T=BA^\T$. There is a symmetric contraction $W$ with $AW=B$. Indeed the prescription $A^\T v\mapsto B^\T v$ on the range of $A^\T$ is a well-defined contraction. Its block column in the orthogonal splitting at that range has the form $(D^\T,E^\T)^\T$, with $D$ symmetric and $E=F(I-D^2)^{1/2}$ for a contraction $F$. The factorization follows from $E^\T E\preceq I-D^2$ by defining $F$ on the range of the square root. A symmetric extension is
\[
 W=\diag(I,F)
 \begin{pmatrix} D&(I-D^2)^{1/2}\\ (I-D^2)^{1/2}&-D\end{pmatrix}
 \diag(I,F^\T).
\]
The middle matrix is orthogonal. Compress the extension to the joint row span and put zero on its complement. In an eigenbasis of that span, $Ua$ and $Va$ are nonnegative multiples of $Aa$ since $U=A(I+W)$ and $V=A(I-W)$. Summing the squared norm differences in that basis gives the cost. For weighted inputs, $\sum_i\sqrt{p_i}|a_i|\le\|a\|$.
\end{proof}

Applied symmetrically at $k>r$, the linear program gives $\delta\le u_k$. The joint row rank is at most $2r$, so Lemma~\ref{lem:polar} yields $u_\infty\le2\sqrt r\,u_k$.

\smallhead{A harmonic bound for sparse designs.}
For a stack $Z=(U^\T,V^\T)^\T$ put
\[
 f(Z)=\inf_{K^\T=-K}\|(J-K)Z\|_F^2,\qquad
 {\cal L}(Z)=\min_Q\|QU-V\|_F^2 ,
\]
where $J=\diag(I,-I)$. Then
\begin{equation}\label{eq:harmonic}
 {\cal L}(Z)\le f(Z)\le2{\cal L}(Z).
\end{equation}
For the upper bound take the skew matrix with upper-right block $Q^\T$ and zero diagonal blocks. For the lower bound align $U$ optimally, which leaves $f$ unchanged. With $W$ as in Lemma~\ref{lem:profiles},
\[
 \begin{aligned}\langle (J-K)Z,ZW\rangle_F&
 =\tr(W(U^\T U-V^\T V))=4\|B\|_F^2={\cal L}(Z),\\
 \|ZW\|_F^2&=2(\|B\|_F^2+\|BW\|_F^2)\le{\cal L}(Z).\end{aligned}
\]
Cauchy proves the claim. In the eigenbasis of $ZZ^\T$, minimizing in each skew entry gives $f(Z)=2B_\infty$ with the spectral normalization of Theorem~\ref{th:bound}.

\smallhead{Sampling for the proof.}
We give the details of a volume sampling argument, using the determinant identities behind leveraged volume sampling~\cite{volreg}. Work with a fixed weighting and discard its zero weights. Let $P$ project onto the row space of $X$, of dimension $r'$ at most $r$. Put $V^\T V=P$, $VV^\T=I_{r'}$, $E=Y(I-P)$, $R=\|E\|_F^2$. Draw $k$ indices independently from
$q_i=(p_i+P_{ii}/r')/2$, and form a matrix $D$ with sampled columns $e_i/\sqrt{kq_i}$. Tilt this sampling law by $\det G$ where $G=VDD^\T V^\T$. Write $\E_*$ for expectation after tilting. For $k>r'$,
\begin{align}
 \E_* DD^\T&\preceq 3I, &
 \E_*G^{-1}&\preceq \frac{k}{k-r'+1}I,\label{eq:voltilt}\\
 \E_*\min_M\|(Y-MX)D\|_F^2&=\frac{k-r'}{k}R .\label{eq:volres}
\end{align}
Indeed, for any $s$-row matrix $H$ the untilted mean of $\det(HDD^\T H^\T)$ is $(k)_s\det(HH^\T)/k^s$, where $(k)_s$ denotes a falling factorial. Expand by Cauchy--Binet and average the independent sampled columns. For $H=V$, weighting by this determinant is equivalent to taking $r'$ volume-weighted columns and $k-r'$ ordinary independent ones in random order. Column $i$ has inclusion probability $P_{ii}$ among the former, by differentiating $\det(V\diag(t_i)V^\T)$ at all ones. Thus the $i$th expected diagonal entry of $DD^\T$ is $(k-r')/k+P_{ii}/(kq_i)\le3$. The adjugate in any unit direction is the determinant after deleting that direction from $V$ in an orthonormal row basis. The same identity at $s=r'-1$ bounds the tilted inverse, since singular samples contribute a nonnegative adjugate but receive no tilted mass. Finally append each row of $Y$ to $V$ in turn. The enlarged sample determinant is $\det G$ times that row's squared regression residual on the sampled rows of $V$, and vanishes on singular samples too. Taking ratios at $s=r'+1,r'$ and summing proves \eqref{eq:volres}.

Let $Z_0=(X^\T,(YP)^\T)^\T$, so $Z_0=H_0 V$ for some $H_0$. If $B_0$ is the smallest Frobenius norm element of the affine space $\{(J-K)H_0:K^\T=-K\}$, then every element $B$ has $\langle B,B_0\rangle_F=\|B_0\|_F^2=f(Z_0)$. Hence by Cauchy with factors $G^{1/2},G^{-1/2}$, also over the tilted law,
\[
 f(Z_0)\le\frac{k}{k-r'+1}\E_* f(Z_0D).
\]
Indeed the squared norm of $B_0G^{-1/2}$ has expectation at most $k f(Z_0)/(k-r'+1)$, and the other factor may be minimized for each sample.

Put $t=u_k$ and $a=k/(k-r')$. Any sampled list uses at most $k$ distinct rows, so its weighted squared orthogonal loss has tilted mean at most $3t^2$. Thus \eqref{eq:volres} gives $R\le3at^2$. Passing from $YD$ to $YP D$ costs at most $\sqrt{3R}$ in root mean square by \eqref{eq:voltilt}. By \eqref{eq:harmonic},
\[
 {\cal L}(Z_0)\le 2a(\sqrt3\,t+\sqrt{3R})^2,\qquad
 L=R+{\cal L}(Z_0).
\]
Since $3+2(\sqrt3+3)^2<50$, Lemma~\ref{lem:polar} proves $u_\infty\le10k t/(k-r)$.

\subsection{The coefficient at the boundary}\label{sec:boundary}

\begin{theorem}[Small-error boundary]\label{th:boundary}
For $d\ge3$ let $U_d(t)$ be the supremum of $u_\infty$ over finite lists with $u_d\le t$. There are absolute $c,C>0$ such that
\[
 \frac{c}{\sqrt d}\le
 \liminf_{t\downarrow0}\frac{U_d(t)}{\sqrt t}
 \le \limsup_{t\downarrow0}\frac{U_d(t)}{\sqrt t}
 \le\frac{C}{\sqrt d}.
\]
The order of limits matters. The error scale below which the estimate is effective need not be uniform in dimension.
\end{theorem}
\begin{proof}
The support reduction for $\delta$ needs at most $d+1$ terms. For such a coefficient vector of $\ell_1$ norm at most one put $a=\|\sum_i a_i x_i\|$ and $b=\|\sum_i a_i y_i\|$, padding by zeros to $d+1$ terms as needed. Omitting any one term leaves norms $a_{-i},b_{-i}$ differing by at most $t$. Since the individual input and output norms agree, the diagonal cancels in their squared difference. Consequently
\[
 (d-1)|a^2-b^2|
 \le t\sum_i(a_{-i}+b_{-i})
 \le t((d+1)(a+b)+2).
\]
As $a+b\ge|a-b|$, this implies
\begin{equation}\label{eq:profiled}
 \delta\le 2t+\sqrt{2t/(d-1)} .
\end{equation}
Using all $2d$ dimensions of Lemma~\ref{lem:profiles} here would lose the factor we seek. We show that at most one input dimension can contribute at this scale.

Fix arbitrary weights on the list, dropping zero weights. Write $G=X^\T X-Y^\T Y$. Two-row fits give $|G_{ij}|\le2t\sqrt{p_i p_j}$, hence $\|G\|_F\le2t$. For $0<t<1/64$ put $s=t^{1/3}$. Let $P$ project onto the right singular directions of $X$ with singular value at least $s$, and let $r=\rank P$. The matrices $XP,YP$ have rank $r$ and their least singular values on that subspace are at least $s$ and $s/\sqrt2$. There is an isometry from the image of $XP$ to that of $YP$ with Frobenius error at most $2t/s$ on these columns. Indeed use their positive Gram square roots on the common right space and the identity $A(A-B)+(A-B)B=A^2-B^2$ in the eigenbases of $A,B$. If $\Pi$ is projection onto the image of $YP$, then
\[
 \|\Pi Y(I-P)\|_F\le 2\sqrt2\,t/s
\]
because $P Y^\T Y(I-P)=-P G(I-P)$. When $r=0$ simply omit the strong part. Put $X_0=X(I-P)$ and $Y_0=(I-\Pi)Y(I-P)$. Their images lie in the respective orthogonal complements, so a fit there combines with the first isometry.

If $r\ge d-1$, each remaining image has dimension at most one. On every unit combination the norm difference for $X_0,Y_0$ is at most $\delta+2\sqrt2\,t/s$, by applying the weighted norm bound to $(I-P)a$ before the output projection. Lemma~\ref{lem:profiles} with joint rank at most two gives
\[
 \sqrt L\le \sqrt2\,\delta+O(t/s)
\]
with an absolute constant.

Suppose instead $r\le d-2$. Let $x_i^{\rm w}$ be the orthogonal projection of $x_i$ off the image of $XP$. Put
\[
 T_0=\|X_0\|_F^2\le d s^2,\qquad
 b_i=(1+\|x_i^{\rm w}\|^2/T_0)^{1/2},
\]
using $b_i=1$ when $T_0=0$. Then $\sum p_i b_i^2\le2$. Rescale each pair by $1/b_i$. In the rescaled input projections onto the strong image choose a maximum-volume basis of size $r$. For each column subtract its combination of those same basis columns, on both sides. All coefficients have absolute value at most one by column replacement. Denote the resulting columns by $a_i',b_i'$. We have $\|a_i'\|\le(r+1)\sqrt{T_0}$. For any two indices a \emph{single} fit of the basis and those two rows gives errors at most $(r+1)t$ on both resulting columns, since $r+2\le d$. Thus
\[
 |(a_i')^\T a_j'-(b_i')^\T b_j'|
 \le (r+1)^2(2\sqrt{T_0}\,t+t^2).
\]
Multiply these columns by $\sqrt{p_i}b_i$ and then multiply the two resulting matrices on the right by $I-P$. The subtracted combinations vanish, because each row of their weighted coefficient matrix is a linear functional of the original weighted strong input columns. The results are precisely $X(I-P),Y(I-P)$. It follows that
\[
 \|(I-P)G(I-P)\|_F\le2(r+1)^2(2\sqrt{T_0}\,t+t^2).
\]
Passing to $Y_0$ changes this bound by at most $8t^2/s^2$. The Powers--St\o rmer estimate from Theorem~\ref{th:bound} now gives squared Procrustes cost on the complements at most $\sqrt{2d}$ times this final bound. Including the two strong-space errors gives $\sqrt L=O_d(t^{2/3})$, uniformly in list length and weights.

Combining both cases with Lemma~\ref{lem:polar} yields $u_\infty\le 2\delta+O_d(t^{2/3})$. Formula~\eqref{eq:profiled} proves the upper limit. The two-simplex construction below with the dimensions as equal as possible and its height chosen as $\sqrt{t/(4d)}$ proves the lower limit.
\end{proof}

\smallhead{The exceptional plane.}
For $d=2$ one has $u_\infty\le4u_2$. Identify unit vectors with complex numbers of modulus one. Write $a_i=y_i\overline{x_i}$ and $b_i=y_ix_i$. An orthogonal fit is a common phase times either the input or its conjugate. Consequently every pair has distance at most $2u_2$ in at least one of the two lists $a,b$. If the diameter of $a$ is at most $4u_2$, use any of its entries as a rotation. Otherwise choose two entries farther apart. Their $b$ entries have distance at most $2u_2$. Every other entry must be within $2u_2$ of one of these two in the $b$ list by the triangle inequality in the $a$ list. Using the first $b$ entry as a reflection phase proves the claim.

\subsection{Conditioning and leverage}\label{sec:linearcondition}

\begin{proposition}\label{prop:linearcondition}
Give the list positive weights $p_i$ summing to one. For $\sigma>0$, suppose $\Sigma=XX^\T\succeq \sigma^2 I$ and $\Lambda=\max_i x_i^\T\Sigma^{-1}x_i$. For $k\ge2$ and $u_k\le \sigma^2/4$,
\[
 u_\infty\le\frac{2\sqrt2(1+\sqrt\Lambda)}{\sigma}\,u_k .
\]
\end{proposition}
\begin{proof}
Let $M=YX^\T\Sigma^{-1}$. The pairwise Gram bound gives
\[
 \|M^\T y_i-x_i\|\le2u_k/\sigma,\qquad
 \|M^\T M-I\|_{\rm op}\le 2u_k/\sigma^2,
\]
using $\|\Sigma^{-1}X\|_{\rm op}\le1/\sigma$. More precisely
$\|(M^\T M-I)x_i\|\le2u_k\sqrt\Lambda/\sigma$
by $\|X^\T\Sigma^{-1}x_i\|^2=x_i^\T\Sigma^{-1}x_i$.
Write $M=QH$ in polar form. Then $\|H^{-1}\|_{\rm op}\le\sqrt2$ and $\|(H-I)x_i\|\le\|(H^2-I)x_i\|$. Apply $H^{-1}$ to $M^\T y_i-x_i$ and use these inequalities to bound $\|Q^\T y_i-x_i\|$.
\end{proof}

The covariance lower bound cannot simply be replaced by bounded leverage. In the two-simplex example below take equal dimensions and uniform weights, so $d$ is odd. The only input dependence has opposite constant coefficients of equal magnitude on the two groups. The row-space projector has diagonal $d/(d+1)$ and every leverage is exactly $d$, its smallest possible maximum at full rank. The smallest covariance eigenvalue can nevertheless tend to zero with the height. Even at this optimal leverage the square-root obstruction persists for every $2\le k\le d$.

\subsection{Why \texorpdfstring{$d$}{d} rows are insufficient for linear stability}

Decompose $\R^d=U\oplus V\oplus \R e$ orthogonally, with dimensions $a,b,1$ and $a,b\ge1$. Take the vertices of a regular unit simplex in $U$ and one in $V$. There are $d+1$ vertices in all. For a vertex $v$ put, with $\alpha=\sqrt{1-t^2}$,
\[
 x_v=\alpha v+t e,\qquad
 y_v=\begin{cases}\alpha v+t e,&v\in U,\\
                   \alpha v-t e,&v\in V.\end{cases}
\]
Averaging the residuals over each simplex shows $u_\infty\ge t\max(\|Qe-e\|,\|Qe+e\|)\ge\sqrt2\,t$ for a best map $Q$.

Suppose a vertex $v_*$ in $V$ is omitted. The remaining vertices from $V$ have identical coordinates $(-\alpha/b,t)$ in the plane spanned by $v_*,e$. Rotate that plane to send this vector to $(-\alpha/b,-t)$, acting identically elsewhere. This matches all remaining $V$ rows. The operator distance of the rotation from identity is $2t/\sqrt{(\alpha/b)^2+t^2}$, so the error on $U$ is at most $2bt^2/\alpha$. If the omitted vertex is in $U$, reflect the targets across $e^\perp$, exchange the two groups, then undo the reflection. Hence $u_d=O_d(t^2)$. Choosing $t$ a small dimension-dependent multiple of $\sqrt\eta$ proves the desired obstruction.

\subsection{A sharp obstruction for small batches}

Let $n$ be the largest power of two at most $d$, with $n\ge16$. There is an $n\times n$ unit-diagonal Gram matrix $G_0$ of rank at most $n/8$ whose principal submatrices of order at most $c_0 n$ have least eigenvalue at least $1/2$, for a sufficiently small absolute $c_0$ and all sufficiently large $n$.

For completeness take $n$ independent Gaussian columns in $r=n/8$ coordinates with entry variance $1/r$. For a fixed unit vector of coefficients the squared length of the combination has law $\chi_r^2/r$, hence probability at most $2e^{-c_1r}$ of deviating by more than $1/8$ from one, by the exponential moment. On each support of size $s=\lfloor c_0 n\rfloor$ a $1/4$-net of the unit sphere has size at most $9^s$ by volume packing. A union bound costs at most $2(9en/s)^s e^{-c_1r}<1$. Passing from net to operator norm costs a factor two by evaluating the quadratic form at a closest net vector. Thus all such Gram matrices lie between $(3/4)I$ and $(5/4)I$. Normalizing columns leaves least eigenvalue at least $3/5$.

Let $W$ be a normalized Walsh--Hadamard matrix of order $n/2$ and set
\[
 H=\begin{pmatrix}0&W\\ W^\T&0\end{pmatrix},\qquad
 G_X=(1-\beta)G_0+\beta I,\qquad G_Y=G_X+\beta H,\quad 0<\beta\le1/2.
\]
The involution $H$ is symmetric, has zero diagonal and eigenspaces of dimension $n/2$ each. Both Grams are positive semidefinite with diagonal one. Realize them by unit columns $X,Y$ in $\R^d$. The intersection $\ker G_0\cap\ker(I+H)$ has dimension at least $3n/8$. On it $Y$ vanishes and $X$ scales lengths by $\sqrt\beta$. Thus $\|QX-Y\|_F^2\ge 3n\beta/8$ for every $Q$ and $u_\infty\ge\sqrt{3\beta/8}$.

Restrict to any at most $k\le c_0 n$ indices. Write $A$ for the restriction of $G_X$, $E$ for that of $\beta H$. We have $A\succeq I/2$. For $D=A^{-1/2}EA^{-1/2}$, the matrices
\[
 A^{1/2},\qquad (I+D)^{1/2}A^{1/2}
\]
are column realizations of the two restricted Grams. By orthogonal equivalence of equal Gram realizations, the difference of their corresponding columns bounds the achievable local errors simultaneously. For each column,
\[
 \|((I+D)^{1/2}-I)A^{1/2}e_i\|
 \le\|D A^{1/2}e_i\|\le\sqrt2\|Ee_i\|
 \le 2\beta\sqrt{k/n}.
\]
The first inequality follows by diagonalizing $D$ and using $|\sqrt{1+u}-1|\le|u|$ for $u\ge-1$. Taking $\beta=(\eta/2)\sqrt{n/k}$ in the stated range completes the proof of Theorem~\ref{th:uniform}. The construction loses conditioning on the whole set while preserving it on every small subset.

\subsection{The two sides of a fixed oversampling factor}\label{sec:windowlower}

The next result locates where the linear constant becomes independent of dimension. Write $C_{d,k}$ for the supremum of $u_\infty/u_k$ over finite lists with $u_k>0$.

\begin{proposition}\label{prop:windowlower}
For sufficiently large $d$ and $1\le s\le d$,
\[
 c\sqrt{\frac{d}{\sqrt d+s}}\le C_{d,d+s}
 \le\min\left\{2\sqrt d,\frac{10(d+s)}s\right\}.
\]
The lower bound holds even when $u_k$ is restricted to be arbitrarily small. Thus along sequences with $d\to\infty$ and $d<k\le2d$, a bounded linear constant is equivalent to $\liminf k/d>1$. The precise divergence as $k/d$ tends to one is unresolved.
\end{proposition}
\begin{proof}
The upper bound is Theorem~\ref{th:linearwindow}. For the lower bound put $m=\lceil\sqrt d\rceil$, $r=d-m$, $N=2d$. We first choose an $r$-by-$N$ matrix $A$ of unit columns, every $r$ of them independent, such that
\begin{equation}\label{eq:spread}
 Av=0\quad\Longrightarrow\quad \|v\|_1\ge c_0\sqrt d\,\|v\| .
\end{equation}
This is the standard almost-Euclidean section estimate underlying Kashin representations~\cite{kashinframe}. For a short proof, the Gaussian construction of the preceding subsection, now with aspect ratio $r/N\ge1/4$, gives all submatrices on $b=\lfloor c_1d\rfloor$ columns singular values in $[1/2,2]$ for a small absolute $c_1>0$. It has full rank on every $r$ columns almost surely. Sort the entries of a kernel vector by decreasing absolute value and form blocks of size $b$. The norm on the first block is at most four times the sum of norms on subsequent blocks by the kernel relation. That sum is at most $\|v\|_1/\sqrt b$ by bounding each entry by the preceding block's mean absolute value. This proves \eqref{eq:spread}.

Take an independent $m$-by-$N$ matrix $B$ with Gaussian entries of variance $1/m$. For each $S$ of size $k=d+s$ let $P_S$ be projection onto $\ker A_S$, where subscripts denote column restriction. Let $P$ project onto the full kernel. One can fix $B$ such that
\[
 \|BP\|_F\ge c_2\sqrt N,\qquad
 \max_{|S|=k}\|B_S P_S\|_F\le C_2\sqrt{m+s+d/m}.
\]
Indeed $m\|BP\|_F^2$ is chi-square with $m(N-r)$ degrees of freedom. The analogous quantities on $S$ have $m(m+s)$ degrees of freedom. The exponential moment at $1/4$ and a union bound over at most $2^N$ choices prove the upper bound for a large enough $C_2$. The first lower bound follows by the second moment or the lower tail.

For each $S$ there is a matrix $M_S$ with
\[
 \max_{i\in S}\|B_i-M_S A_i\|
 \le\frac{\|B_SP_S\|_F}{c_0\sqrt d},
\]
where $A_i,B_i$ denote columns. To see this, the distance to the subspace $\{MA_S\}$ in maximum column norm is the supremum of $\langle B_S,H\rangle_F$ over $HA_S^\T=0$ with $\sum_i\|H_i\|\le1$, by finite-dimensional norm duality. Such $H$ satisfies $H=HP_S$ and $\|H\|_F\le1/(c_0\sqrt d)$. The latter follows from \eqref{eq:spread} applied to each row, extending by zeros, and the triangle inequality for the vector of absolute row sums.

Use unit inputs $x_i=(A_i,0)$ and targets
\[
 y_i=\frac{(A_i,t B_i)}{\sqrt{1+t^2\|B_i\|^2}} .
\]
On $S$ exponentiate the skew matrix with lower-left block $tM_S$, upper-right block $-tM_S^\T$ and zero diagonal blocks. The resulting orthogonal map has error at most
$C_3t\sqrt{(\sqrt d+s)/d}+O_{d,A,B}(t^2)$
uniformly over all $S$, since there are finitely many for fixed $d$. Conversely the entire input matrix vanishes on the range of $P$, while the bottom block of the target matrix multiplied by $P$ has Frobenius norm at least $c_2t\sqrt N-O_{d,B}(t^3)$. Dividing by $\sqrt N$ gives the required global lower bound as $t$ tends to zero.
\end{proof}

\begin{proposition}[Every fixed fraction below one]\label{prop:fixedfraction}
Fix $0<\theta<1$. For all sufficiently large $d$, $2\le k\le\theta d$, and $0<\eta\le c_\theta\sqrt{k/d}$, there are lists with $u_k\le\eta$ and $u_\infty\ge c_\theta(d/k)^{1/4}\sqrt\eta$.
\end{proposition}
\begin{proof}
The small-batch construction handles $k\le c d$ with absolute constants, so it suffices to show a lower bound of order $\sqrt\eta$ for fixed $\theta$ and larger $k$. Put $r=\lceil(1+\theta)d/2\rceil$, $q=\lfloor(d-r)/2\rfloor$. There is a unit-diagonal Gram $G_0$ on $d$ columns of rank at most $r$ with every principal submatrix of order at most $\theta d$ bounded below by $b_\theta I$, where $b_\theta>0$. Indeed draw a Gaussian $r$-by-$d$ matrix of entry variance $1/r$. Its operator norm is bounded by an absolute constant $C$ with probability at least $3/4$ by the Gaussian tail on a $1/4$-net. For a fixed unit vector the probability that its image has norm at most $2a$ is at most $(C'a)^r$ by the Gaussian density and ball volume. On the bounded norm event, a singular value below $a$ on some support of size $j=\lfloor\theta d\rfloor$ entails a vector on an $a/C$-net with image norm at most $2a$. The union bound is at most $2^d(1+2C/a)^j(C'a)^r$, less than $1/4$ for sufficiently small $a$ depending on $\theta$. Normalizing columns loses at most a factor $C$ in the lower singular value.

Let $G_1$ be the Gram of the $q$ coordinate vectors repeated as evenly as possible across the $d$ columns. Its norm is at most $\lceil d/q\rceil$. Use the two Grams
\[
 G_X=(1-\beta)G_0+\beta I,\qquad
 G_Y=(1-\beta)G_0+\beta G_1,\qquad 0<\beta\le1/2 .
\]
On the joint kernel of $G_0,G_1$, of dimension at least $d-r-q$, the first realization scales norms by $\sqrt\beta$ and the second vanishes. Thus $u_\infty\ge c'_\theta\sqrt\beta$. The same square-root comparison as in the small-batch construction gives $u_k\le C_\theta\beta$ on every allowed subset, using $G_X\succeq b_\theta I/2$ on that subset. Choose $\beta=\eta/C_\theta$ with $C_\theta$ enlarged if necessary.
\end{proof}

\section{Sharpness for independent signs}\label{sec:curvesharp}

At the largest possible population loss, a small batch can still look almost perfectly aligned. Independent sign vectors attain both coefficients in Theorem~\ref{th:bound} asymptotically, even when the number of sampled pairs grows.

\begin{proposition}\label{prop:curvesigns}
Let $x,y$ be independent and uniform on $\{\pm d^{-1/2}\}^d$. Then $L=2$ and, whenever $2\le k=o(d)$,
\[
 L_k=(1+o(1))\,\frac{k-1}{2d+k-2}.
\]
\end{proposition}

\begin{proof}
Here $C=I_{2d}/d$ and $\|S\|_F^2=2/d$. Both lower bounds in Theorem~\ref{th:bound} equal $(k-1)/(2d+k-2)$.

For the reverse estimate let $X,Y$ have the sampled vectors as rows, and write $XX^\top=I+A$, $YY^\top=I+B$. The empirical optimum is at most
\[
 \frac1k\big\|\sqrt{I+A}-\sqrt{I+B}\big\|_F^2 .
\]
Indeed, by polar decomposition the product of the two square roots has the same nonzero singular values as $X^\top Y$, and its trace is bounded by its nuclear norm. For $u\ge-1$,
\[
 \big|\sqrt{1+u}-1-u/2\big|
 =\tfrac12\big(\sqrt{1+u}-1\big)^2\le u^2/2 .
\]
Thus the squared Frobenius norm of the remainder for $A$ is at most $\tr(A^4)/4$, and similarly for $B$. Since $\E\|A-B\|_F^2=2k(k-1)/d$, the triangle inequality in mean square gives
\begin{equation}\label{eq:curveupper}
 \sqrt{L_k}\le \sqrt{\frac{k-1}{2d}}
             +\sqrt{\frac{\E\tr(A^4)}{k}} .
\end{equation}

The fourth moment is
\[
 \E\tr(A^4)=k(k-1)\left[
 \frac{2k-1}{d^2}+\frac{(k-2)(k-3)-2}{d^3}\right].
\]
To see this, expand the trace around a cycle of four indices. Adjacent indices must differ. With two distinct indices the product is the fourth power of a normalized sum of $d$ fair signs, of expectation $3/d^2-2/d^3$. With three, condition on the repeated row to obtain $1/d^2$. With four, successively average independent rows using $\E xx^\top=I_d/d$ to obtain $1/d^3$. The respective counts, after removing a factor $k(k-1)$, are $1$, $2(k-2)$ and $(k-2)(k-3)$. The second term of \eqref{eq:curveupper} is consequently $O(\sqrt{k/d})$ times the first.
\end{proof}

\smallhead{A finite comparison.}
At $d=32$ the two-row expectation in Proposition~\ref{prop:curvesigns} is $0.01608$ by summing over two independent binomial counts of agreeing signs. The common lower bound is $0.015625$. An alternative with the same $C$ takes $x$ uniform on signed basis vectors and $y=\pm x$ with an independent fair sign. Only two draws on the same axis with opposite relative signs incur loss, giving $L_2=1/32$.

\section{What complete marginals leave unresolved}\label{sec:curvemarginals}

The same second moment can also give a very loose bound. Suppose a statistician knows the entire distribution of each representation separately and all cross moments of order two. These data determine $L$ exactly. How much of $L$ will a batch of size $k$ reveal?

For a law $P$ with $L(P)>0$, write $r_k(P)=L_k(P)/L(P)$ and let $\mathcal I(P)=(P_x,P_y,C)$ consist of both marginal laws and the full joint second moment. The only observations in the next result are $\mathcal I(P)$ and $k$.

\begin{theorem}\label{th:curvemarginals}
Fix $d\ge2$. Among finitely supported laws of paired unit vectors with zero means, $L>0$ and positive definite $C$,
\[
 \lim_{k\to\infty}\ \inf_{\psi}\ \sup_P\
 \E\big|\psi(\mathcal I(P),k)-r_k(P)\big|=\tfrac12 ,
\]
where the expectation allows internal randomization. For every fixed $k\ge2$ the ratio of two values of $L_k$ at the same $\mathcal I$ can be arbitrarily large.
\end{theorem}

\begin{proof}
First work in two dimensions and allow singular $C$. Take $0<t<1/3$, put $q=2t/(1-t)$, $a=\sqrt{1-q}$, $b=\sqrt q$, and let $\sigma,\tau$ be independent fair signs. Use the following two couplings, multiplying both vectors in each draw by one additional common fair sign. This last sign centers the marginals and leaves every fit unchanged.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Probability & Law $P$ & Law $Q$\\
\midrule
$t$   & $x=e_2,\ y=-e_2$ & $x=y=e_2$\\
$1-t$ & $x=y=(a,b\sigma)$ & $x=(a,b\sigma),\ y=(a,b\tau)$\\
\bottomrule
\end{tabular}
\end{center}
The marginals agree across laws. In both cases the diagonal blocks of $C$ are $\diag(1-3t,3t)$ and the cross blocks are $\diag(1-3t,t)$. Hence $L=4t$. We claim
\begin{equation}\label{eq:curveinterval}
\begin{aligned}
 r_k(P)&\le 2(k-1)t,\\
 r_k(Q)&\ge (1-t)^{k-1}\max\left\{\frac14,\,
 1-\frac{1+\sqrt{k-1}+q/[2(1-q)]}{k}\right\}.
\end{aligned}
\end{equation}

For $P$, use the identity if the batch has no rare row and reflect the second coordinate otherwise. Under reflection each rare row costs zero and each common row costs $4q$. The expected cost is $4q(1-t)[1-(1-t)^{k-1}]$. Divide by $4t$ and take a union bound.

For $Q$, keep just the contribution from the event of no rare row, of probability $(1-t)^k$. Write $r=\bar\sigma$, $s=\bar\tau$ and $w=\overline{\sigma\tau}$ for the sample averages on this event. The empirical cross moment $M$ satisfies
\[
 M=\begin{pmatrix}a^2&ab s\\ ab r&b^2w\end{pmatrix},
 \qquad
 \|M\|_*^2=\|M\|_F^2+2a^2b^2|w-rs| .
\]
Each of $r,s,w$ has second moment $1/k$. Also $w-rs=\sigma^\top H\tau/k$ for the centering projector $H$ and the two vectors of sampled signs. Its second moment is $\|H\|_F^2/k^2=(k-1)/k^2$. Applying Cauchy--Schwarz and $\sqrt{a^4+u}\le a^2+u/(2a^2)$, the conditional expected cost $2-2\E\|M\|_*$ is at least
\[
 2q\left(1-\frac{1+\sqrt{k-1}+q/[2(1-q)]}{k}\right).
\]
It is also at least the conditional two-row expectation. Indeed, averaging the leave-one-out objectives before minimizing proves monotonicity in sample size. For two common rows exactly one sign sequence changes with probability $1/2$. In that case the two Gram matrices have off-diagonal entries $1$ and $1-2q$ up to a common sign, giving cost $2-2\sqrt{1-q}$ by simultaneous diagonalization. The other cases cost zero. Thus the conditional expectation is at least $1-\sqrt{1-q}\ge q/2$. Multiplying both estimates by $(1-t)^k/(4t)$ proves \eqref{eq:curveinterval}.

Zero padding preserves the relevant nuclear norms in every $d\ge2$. To make $C$ positive definite, replace a draw with probability $\eta=t^2$ in both laws by two independent uniform signed basis vectors. The summaries still agree across laws and the new second moment dominates $(\eta/d)I_{2d}$. Replacing one pair changes the batch optimum by at most $4/k$, since every candidate incurs per-row loss in $[0,4]$. Coupling the draws changes $L_k$ by at most $4\eta$, and the population optimum changes by at most $4\eta$ as well.

For fixed $k\ge2$, the perturbed costs under $P$ and $Q$ are respectively $O_k(t^2)$ and $\Omega_k(t)$ as $t\downarrow0$. For the minimax claim set $t=k^{-2}$. The two fractions tend to zero and one. An estimator with the same input in both cases has maximum expected absolute error at least half their separation. The constant $1/2$ attains the matching upper bound because $0\le r_k\le1$.
\end{proof}

\smallhead{How wide is the ambiguity?}
Before the full-rank perturbation, $k=512$ and $t=k^{-2}$ give $L=1/65536$ with fractions below $0.00390$ and above $0.9520$. Every intermediate fraction is possible. Mix the two laws independently on each draw. The summaries stay fixed and the expected optimum is polynomial in the mixing weight, by conditioning on the choices for the $k$ draws. For rational $t$ the endpoint laws are two pairings of identical finite multisets after clearing denominators.

The theorem concerns a normalized loss and a sequence of laws with $L\to0$. It permits ill-conditioning and does not preclude absolute-error guarantees, consistency for a fixed law or estimation from the paired observations themselves.

\section{Why no fixed finite set of smooth averages suffices}\label{sec:smooth}

Higher moments could separate the particular two couplings in the previous section. We next allow an experimenter to specify any finite number of smooth measurements of a single pair and obtain their \emph{exact} population averages. The constraint concerns how observations are made. We allow arbitrary precision and subsequent computation. Moment matching is classical \cite{han,wu}. Elicitation complexity \cite{elicit} concerns a wider class of population operations.

\begin{theorem}[Preselected measurements]\label{th:smooth}
For each $k$, choose any finite list of real functions on pairs of unit vectors that extend to $C^2$ functions in a neighborhood of the product of spheres. Augment $\mathcal I$ in Theorem~\ref{th:curvemarginals} with all their expectations. Both conclusions of that theorem still hold, including for lists of arbitrary finite length depending on $k$ and $d$. In particular they hold for the complete joint moment tensors up to any finite degree chosen as a function of $k$.
\end{theorem}

\begin{proof}
Fix the list at the current $k$ and include the entries of $zz^\T$ in it. Write $f$ for the vector of these functions. Work first on two coordinates, padding by zeros. For $a\in(0,1]$, let $F_a^+$ and $F_a^-$ be the two laws
\[
 x=\zeta(\sqrt{1-a},\sigma\sqrt a),\qquad
 y=\zeta(\sqrt{1-a},\pm\sigma\sqrt a),
\]
with $\zeta,\sigma$ independent fair signs. Write $F_a^0=(F_a^++F_a^-)/2$. At each scale the two marginals agree across all three laws. Define
\[
 g(a)=\frac{\E_{F_a^+} f-\E_{F_a^-} f}{a}.
\]
This vector has a finite limit as $a\downarrow0$. Indeed, conditional on $\zeta$ its numerator is half a mixed rectangular difference in the second input and output coordinates, with side lengths $2\sqrt a$. The first coordinates are held fixed. Integrating the continuous mixed derivative over that rectangle proves the limit.

Choose finitely many $u_j>0$ for which $g(u_j)$ are a basis of the span of all $g(a)$. Let $s=t^2$ and send $t\downarrow0$ for this fixed list. Write
\[
 g(t)-g(s)=\sum_j c_j g(u_j),\qquad \rho=\sum_j|c_j|=o(1).
\]
The coefficient estimate follows from continuity of coordinates in a fixed finite basis. Use the following unnormalized pair of laws. Omit terms with zero coefficient.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Mass & First law $P$ & Second law $Q$\\
\midrule
$1$ & $F_s^+$ & $F_s^0$\\
$s/(2t)$ & $F_t^-$ & $F_t^+$\\
$s|c_j|/(2u_j)$ for each $j$ & $F_{u_j}^{\sign c_j}$ & $F_{u_j}^{-\sign c_j}$\\
$s^2$ & independent signed axes & independent signed axes\\
\bottomrule
\end{tabular}
\end{center}
Here signed axes are uniform on $\{\pm e_i:1\le i\le d\}$ independently for input and output. The first two rows contribute $s[g(s)-g(t)]/2$ to the difference of the feature integrals. The other rows cancel this exactly. Divide both laws by the common mass $Z=1+o(1)$. Their marginal laws, measurements and full second moments now coincide exactly. The last row ensures positive definiteness.

On just the first two rows of the table, the unnormalized optimal loss is $2s$. The cross matrix is diagonal with second entry $s/2$ and nonnegative first entry, so identity is optimal for either law. Evaluating identity on the remaining rows gives
\[
 2s\le ZL\le 2s+2s\rho+4s^2 .
\]
Under $P$ use identity unless any sample comes from the second row, in which case reflect coordinate two. The second row always fits. The expected common-row contribution is at most $4s\,ks/(2t)$ by the union bound. The correction rows cost at most $4u_j$ each under either choice. Thus
\[
 L_k(P)\le 2k s^2/t+2s\rho+4s^2 .
\]
Under $Q$, all draws come from the first row with probability $Z^{-k}$. Conditional on this event the earlier estimate for the common rows in \eqref{eq:curveinterval}, with $q=s$, applies. In particular, as $t$ tends to zero with $k$ fixed,
\[
 r_k(P)\longrightarrow0,\qquad
 \liminf r_k(Q)\ge\max\left\{1/4,1-\frac{1+\sqrt{k-1}}{k}\right\}.
\]
Both laws have strictly positive $L_k$ for $k\ge2$ by Theorem~\ref{th:bound}. The ratio is unbounded. At each $k$ half the last lower bound is also a lower bound on worst-case absolute estimation error, uniformly over deterministic finite choices of the list. Sending $k$ to infinity proves the minimax conclusion.
\end{proof}

\smallhead{Why the order of information matters.}
The list is fixed before seeing either marginal. Arbitrary randomized postprocessing is permitted. The theorem does not cover privately randomized measurement lists. For finite marginal supports, a list chosen \emph{after} seeing the supports can recover the entire coupling. For a point $u$ in one support use
\[
 p_u(x)=\prod_{v\ne u}\frac{\|x-v\|^2}{\|u-v\|^2}.
\]
It is the point indicator on that support. Taking expectations of products of one such polynomial per side gives every joint atom mass. Thus even polynomial measurements have different power under this reversal of quantifiers.

\subsection{A quantitative version for joint moments}

Suppose the feature list consists of every monomial of total degree at most $m\ge2$. One can take $s=\delta^2/(k m^2)$ and $t=\delta/m^2$ for any $\delta\downarrow0$ as $k\to\infty$, uniformly in $m=m(k)$. The preceding construction then gives
\[
 L\sim2\delta^2/(k m^2),\qquad r_k(P)\to0,\qquad r_k(Q)\to1 .
\]
To see this, each entry of $g(a)$ is a polynomial of degree at most $\lfloor m/2\rfloor-1$. The only surviving contrasts have odd powers on both second coordinates and an even combined power on the first coordinates, by averaging the signs. Dividing by $a$ leaves a polynomial.

Here choose $u_0,\ldots,u_m$ as the extrema of the degree-$m$ Chebyshev polynomial mapped to $[t,1]$, in increasing order. Let $\ell_j$ be the Lagrange basis. Interpolation gives the required correction using $c_j=\ind_{\{j=0\}}-\ell_j(s)$. Since $s<t$, the signs of $\ell_j(s)$ alternate starting positive, with $\ell_0(s)>1$. Hence
\[
 \rho=\sum_j|\ell_j(s)|-1
 =T_m\left(1+\frac{2(t-s)}{1-t}\right)-1
 =O(m^2t)=O(\delta).
\]
The equality interpolates the alternating values at the extrema, and the estimate follows from $T_m(\cosh u)=\cosh(mu)$. All correction nodes are at least $t$, so $k(Z-1)\le ks(1+\rho)/(2t)+ks^2=O(\delta)$. Applying the earlier estimates proves the claim. This exhibits a range of failure. It does not prove a converse at that degree.

\smallhead{An exact arithmetic check.}
At $m=32$, $k=512$, $\delta=.001$ we rounded the relative extrema locations to rationals of denominator $2\cdot 10^{12}$, retained the endpoints, and recomputed the interpolation weights exactly. The companion script verifies $\sum_j c_j u_j^p=t^p-s^p$ for $p=0,\ldots,32$ with rational arithmetic. Thus all monomial contrasts through total degree 66 cancel. Here $\rho<.002001$, $L\approx3.82\cdot10^{-12}$, and the finite bounds give $r_k(P)<.0030$, $r_k(Q)>.9524$. We used $ZL=2s(1+\rho/2+s)$, since the correction coefficients sum to zero and the cross matrix remains positive semidefinite. This calculation illustrates how small the denominator can become. It does not require numerical sampling of the very rare rows.

\section{Absolute ambiguity at maximum population loss}\label{sec:macro}

The small denominators in Theorems~\ref{th:curvemarginals} and~\ref{th:smooth} are unavoidable at fixed $d$ as $k$ grows if the two relative curves stay separated by a positive constant. Indeed the empirical cross moment has mean squared Frobenius error at most $1/k$, so the nuclear norm formula gives $0\le L-L_k\le 2\sqrt{d/k}$. In growing dimension a different mechanism is possible. A batch fits diffuse coordinates almost perfectly but cannot fit independent signs on a repeatedly sampled direction. Neither marginal tells us how much diffuse energy the two sides present \emph{on the same row}.

For $m\ge2$ let $\mathcal I_m$ consist of both complete marginal laws and all joint monomials through total degree $m$ in a single paired row. In particular $\mathcal I_2=\mathcal I$. Define
\[
 \mathcal A_m(d,k)=\sup_{\mathcal I_m(P)=\mathcal I_m(Q)}
          |L_k(P)-L_k(Q)|
\]
over finite unit-vector laws. Half this diameter is the minimax absolute prediction error from the exact summary, by taking the midpoint of the range for each summary and using a two-law lower bound. This statement makes no computational claim.

\begin{theorem}[Absolute precision of joint moments]\label{th:macro}
For absolute constants $c_*,C_*>0$, every $m,k\ge2$ and every even $d\ge4$,
\[
 \frac{c_*}{m}-C_*\left(k^{-1/2}+k/d\right)
 \ \le\ \mathcal A_m(d,k)\ \le\ \frac{C_*}{m}.
\]
The upper bound holds in every dimension and uses only the joint moments. The lower bound can require zero means, positive definite $C$, $L=2$, and \emph{constant} leverage $d$ on each side, the smallest possible maximum for full rank. For $m=2,3$ one can replace $c_*/m$ by $1$. In particular, with $1\ll k\ll d$ the same complete marginals and joint second moment can give $L_k$ tending to $1$ and $2$ respectively.
\end{theorem}

Thus every fixed moment degree can leave an absolute ambiguity at maximal loss. Increasing the degree uniformly resolves absolute loss at order $1/m$ in the worst case across dimensions and batch sizes. In contrast, Theorem~\ref{th:smooth} rules out the analogous guarantee for \emph{relative} error without a population loss floor. A moment method for estimating population shape distance from samples \cite{shape} addresses a different target. Here the population value is known exactly.

\subsection{When marginals suffice and when they do not}

Let $A_x=\E xx^\T,A_y=\E yy^\T$. With unit columns $X,Y$ from a batch, the polar estimate in Proposition~\ref{prop:curvesigns} and $|\sqrt u-1|\le |u-1|$ give
\begin{equation}\label{eq:macroflat}
 L_k\le 2(k-1)\{\tr(A_x^2)+\tr(A_y^2)\}.
\end{equation}
Indeed $\E\|X^\T X-I\|_F^2=k(k-1)\tr(A_x^2)$, and similarly for $Y$. Consequently two isotropic marginals force $L_k\le4(k-1)/d$ for every coupling. More generally the same order holds if both second moments have operator norm $O(1/d)$. Minimum possible maximum leverage alone does not imply this spectral condition.

Here is a sharper necessity statement. On each side project onto a chosen subspace of large eigenvalues and its orthogonal complement, denoted by subscripts $h,l$ respectively. Write $s_x=\E\|x_h\|^2$ and $A_{xl}=\E x_l x_l^\T$, and likewise for $y$. The Gram trace-norm inequality in Theorem~\ref{th:bound} gives
\begin{equation}\label{eq:macrospike}
 L_k\le 2(s_x+s_y)+\sqrt{(k-1)\tr(A_{xl}^2)}
                      +\sqrt{(k-1)\tr(A_{yl}^2)} .
\end{equation}
Indeed bound $\E\|X^\T X-I\|_*/k$ by the sum of three terms. The Gram matrix of $X_h$ and its diagonal each cost $s_x$ in expectation, and the off-diagonal part of $X_l^\T X_l$ costs at most its root mean squared Frobenius norm divided by $\sqrt k$. Repeat for $Y$. Taking the top $\lceil Rk\rceil$ directions on each side, or all if fewer, bounds the last two terms together by $2/\sqrt R$. Hence any batch loss bounded away from zero requires nonvanishing marginal mass in $O(k)$ directions on at least one side. Concentration alone does not imply ambiguity. For example, two marginals supported on a single common line and the cross moment already fix the full law of the relative sign.

A more precise formula holds when the two scales are separated.

\begin{proposition}[Separated spectra]\label{prop:macroprofile}
Suppose each high subspace has dimension at most $r\le k$. Put $a=\|x_l\|$, $b=\|y_l\|$, $M_h=\E x_h y_h^\T$. Then
\[
 \left|L_k-2+2\|M_h\|_*+2\E[ab]\right|
 \le 6\sqrt{r/k}
       +4\sum_{\nu=x,y}\big(k\tr(A_{\nu l}^2)\big)^{1/4}.
\]
If the right side vanishes, the width compatible with $\mathcal I$ is at most $1+o(1)$. In this regime the two extremes of Theorem~\ref{th:macro} for $m=2$ are sharp.
\end{proposition}
\begin{proof}
Split $XY^\T/k$ into four blocks. In each of the three blocks with a high side the expected nuclear deviation from its mean is at most $\sqrt{r/k}$ by rank and Frobenius variance. A mixed mean such as $\E x_hy_l^\T$ has nuclear norm at most $(r\tr A_{yl}^2)^{1/4}$. To see this, test against an orthogonal map, project its image of $y_l$ onto the input high subspace and apply Cauchy--Schwarz. The expected squared projection is at most the sum of the top $r$ eigenvalues of $A_{yl}$, at most $\sqrt{r\tr A_{yl}^2}$. Apply the same bound on the opposite side.

For the low-low block put $G=X_l^\T X_l$, $H=Y_l^\T Y_l$, $D_a=\diag(a_1,\dots,a_k)$, $D_b=\diag(b_1,\dots,b_k)$. Its nuclear norm equals $\|\sqrt G\sqrt H\|_*/k$ by partial isometries. Replace the square roots by the two diagonal matrices. The first replacement costs in expectation at most
\[
 \left(k^{-1}\E\|\sqrt G-D_a\|_F^2\right)^{1/2}
 \le\left(k^{-1}\E\|G-D_a^2\|_*\right)^{1/2}
 \le (k\tr A_{xl}^2)^{1/4}
\]
by the product bound for Frobenius norms and Powers--St\o rmer. The other replacement has the corresponding bound. The remaining diagonal nuclear norm divided by $k$ averages to $\E[ab]$. Combining the estimates and multiplying by two proves the formula. At fixed summaries $\|M_h\|_*$ and both scalar marginals are fixed. For $a,b\in[0,1]$, the range of $\E[ab]$ lies between $\max(0,\E a+\E b-1)$ and $\min(\E a,\E b)$, at most $1/2$ apart.
\end{proof}

\subsection{A coupling that hides its diffuse energy}

\begin{proof}[Lower bound in Theorem~\ref{th:macro}]
Let $q=\lfloor m/2\rfloor-1$. We first construct two finite laws $\nu_+,\nu_-$ on $[0,1]$ agreeing on powers through $q$, whose equal mixture has mean $1/2$, and with
\begin{equation}\label{eq:macrosqrt}
 \left|\int\sqrt u\,d(\nu_+-\nu_-)(u)\right|
 \ \ge\ 1/(18\pi q)\quad(q\ge1).
\end{equation}
For $q=0$ use point masses at one and zero, giving gap one. This is a moment-matching construction \cite{han,wu}. We give an explicit finite witness for the classical \href{https://www.math.kent.edu/~varga/pub/paper_150.pdf}{Bernstein approximation scale of $|x|$} after the substitution $u=x^2$.

For $q\ge1$ use the uniform measure on the $8q$ points $\theta_j=2\pi j/(8q)$, $0\le j<8q$, and put
\[
 K_q(\theta)=q^{-1}\left|\sum_{j=0}^{q-1}e^{\mathrm i j\theta}\right|^2,
 \qquad f(\theta)=K_q(\theta)\cos(2q\theta),\qquad u=\sin^2(\theta/2).
\]
The Fourier coefficients of $f$ are nonnegative, supported on $q<|j|<3q$, and sum to $q$. Thus $f$ annihilates $1,u,\ldots,u^q$ on the grid since all product frequencies are nonzero and below $8q$ in magnitude. Direct integration on the circle gives Fourier coefficient $-2/(\pi(4j^2-1))$ for $|\sin(\theta/2)|$ at each $j\ne0$. This series converges absolutely. For each frequency of $f$, the grid also selects all aliases differing by a multiple of $8q$, each of the same negative sign. Hence $|\E_\theta f\sqrt u|\ge 1/(18\pi q)$ using the unaliased terms alone. The positive and negative parts of $f$ have equal mass at most $1/2$ because $\E_\theta K_q=1$. Push them to $u$ and normalize. This at least doubles the gap. If their common mean is $v$, mix each normalized law equally with a point mass at $1-v$, obtaining \eqref{eq:macrosqrt}.

Draw $V$ as a fair bit. Under one coupling draw $U$ from $\nu_+$ when $V=1$ and from $\nu_-$ otherwise. Under the other interchange the two laws. These couplings have identical scalar marginals. Their mixed moments through total degree $q+1$ agree because a mixed term using $V$ has $U$-degree at most $q$. But their values of $\E\sqrt{UV}$ differ by half the gap in \eqref{eq:macrosqrt}, or by $1/2$ for $q=0$.

For $d=2D$ split the coordinates into a single axis $e$, a block of size $D-1$ and one of size $D$. Let $\sigma$ be a fair sign, and $w,v$ independent uniform signed coordinate vectors in the two blocks respectively. For $0<\gamma<1$ use the random lift
\[
 X(u)=\sqrt{(1-u)(1-\gamma)}\,\sigma e
        +\sqrt{(1-u)\gamma}\,w+\sqrt u\,v .
\]
Set $x=X(U),y=X'(V)$ using fresh independent lift randomness on the two sides. Both are centered unit vectors, with zero cross moment even conditionally on $U,V$. Thus $L=2$. Conditional expectation of a monomial removes every odd block degree by symmetry. A monomial of total degree through $m$ leaves a polynomial in $(U,V)$ of degree at most $q+1$. This proves identical $\mathcal I_m$. Both second moments are diagonal with entries
\[
 (1-\gamma)/2,\qquad \gamma/(2(D-1)),\qquad 1/(2D)
\]
on the respective blocks. They are nonsingular and every realized leverage equals $2(1-u)D+2uD=d$ on its side.

Here is a direct finite bound for these lifts. Delete the middle block on each side, changing the empirical nuclear norm of $XY^\T/k$ by at most $2\sqrt\gamma$ by the triangle inequality on rank-one terms. The remaining entries involving $e$ have rank at most two, mean zero and expected squared Frobenius norm at most $1/k$. Their expected nuclear norm is at most $\sqrt{2/k}$. The last-block empirical matrix is a sum of signed one-entry matrices with magnitudes $\sqrt{U_iV_i}/k$. Its nuclear norm is at most their sum. Each term with neither coordinate repeated on its own side contributes its full magnitude, since its row and column are disjoint from all other terms. The expected loss from repeated coordinates is at most $2(k-1)/D$ by a union bound. Consequently
\[
 |L_k-2+2\E\sqrt{UV}|
 \le 4\sqrt\gamma+2\sqrt{2/k}+4(k-1)/D .
\]
Take $\gamma=k^{-2}$. This proves the lower bound, including when $m$ grows. At $q=0$ the same-block and opposite-block couplings have $\E\sqrt{UV}=1/2$ and zero respectively. They satisfy Proposition~\ref{prop:macroprofile} with $r=1$ when $1\ll k\ll d$. The small middle block in the lift is used to equalize leverage. If that constraint is dropped one can use just the single axis and a diffuse signed coordinate block.
\end{proof}

\smallhead{Finite checks.}
At $d=262\,144$ we evaluated the lift on 32 independent batch pairs per setting. At $k=256$ and $m=2,4,8$ the observed absolute differences of the two mean fitted costs were $.871,.099,.024$ respectively. Standard errors of the signed differences were $.014,.012,.010$. The corresponding limiting gaps computed from the scalar grid are $1,.104,.036$. These finite checks use the actual sampled nuclear norms, dropping coordinates which are identically zero in each batch. They illustrate the size of finite-batch effects. Exact moment equality follows from the grid argument, independent of these simulations.

\subsection{A dimension-free converse for all moment-matched laws}

A polynomial approximation on the spectrum of the full empirical cross matrix can pay for the dimension or the batch size. Instead use a \href{https://arxiv.org/abs/math/0508519}{Lindeberg replacement argument}, changing one observation at a time. The symmetric dilation of its contribution has rank at most two, even when the other observations have a large spectral norm.

\begin{lemma}[One-row replacement]\label{lem:macroreplace}
Let $B$ be any fixed real symmetric matrix. Suppose $D,D'$ are random symmetric matrices of rank at most two, of operator norm at most one, with matching joint entry moments through degree $n\ge1$. Then, writing $|A|=(A^2)^{1/2}$ for symmetric $A$,
\[
 \big|\E\tr|B+D|-\E\tr|B+D'|\big|\le C_0/n
\]
with an absolute constant independent of the matrix size and of $B$.
\end{lemma}
\begin{proof}
Smooth $|\cdot|$ by convolution with the even probability density $K_T(u)=T K(Tu)$, where $K(u)$ is proportional to $(\sin(u/4)/(u/4))^4$. Its first absolute moment is finite. Its Fourier transform, in the angular frequency convention, vanishes outside $[-1,1]$, by writing the sinc factor as the transform of the uniform law on $[-1/4,1/4]$ and convolving four copies. Denote the smoothed absolute value by $f_T$. The error $r_T=f_T-|\cdot|$ is even, nonnegative, and nonincreasing on the positive half-line by the Lipschitz inequality. Its value at zero is $O(1/T)$ and it vanishes at infinity by dominated convergence. Its total variation is therefore $O(1/T)$.

A rank-two symmetric perturbation changes the number of eigenvalues below any threshold by at most two. Intersect a subspace on which the shifted quadratic form is negative with the perturbation kernel and then reverse roles. Integrating these counting functions against $dr_T$ gives
\[
 \big|\tr r_T(B+D)-\tr r_T(B)\big|\le2\,\operatorname{Var}_{\R}(r_T)=O(1/T).
\]
The same bound holds for $D'$. In particular smoothing costs no factor proportional to the dimension.

By $|v|=(2/\pi)\int_0^\infty(1-\cos(tv))t^{-2}dt$ and symmetry,
\[
 f_T(v)-f_T(0)=\frac2\pi\int_0^T
                  \widehat K_T(t)\frac{1-\cos(tv)}{t^2}\,dt .
\]
For each $t\ge0$ expand $e^{\mathrm i t(B+D)}$ in insertions of $D$ around $e^{\mathrm i tB}$ using
\[
 e^{\mathrm i t(B+D)}
 =e^{\mathrm i tB}+\mathrm i\int_0^t
 e^{\mathrm i(t-s)B}D e^{\mathrm i s(B+D)}\,ds .
\]
Iterating gives terms of degrees zero through $n$ in the entries of $D$, whose expected traces agree with those for $D'$. The remainder has $n+1$ insertions with unitary propagators on a time simplex of volume $t^{n+1}/(n+1)!$. Bound one insertion by its nuclear norm, at most two, and the others in operator norm. Its trace is bounded in modulus by $2t^{n+1}/(n+1)!$. Taking real parts and integrating, the smoothed difference is at most
\[
 \frac{8}{\pi}\frac{T^n}{n(n+1)!}.
\]
Choose $T=n/(2\mathrm e)$ and use $n!\ge(n/\mathrm e)^n$. Adding the smoothing error proves the lemma.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:macro}]
Use the unnormalized sum $N=\sum_{i=1}^k x_i y_i^\T$ and symmetric dilation
$\mathcal D(N)=\left(\begin{smallmatrix}0&N\\N^\T&0\end{smallmatrix}\right)$, so $L_k=2-\E\tr|\mathcal D(N)|/k$. Replace one row law at a time and condition on all other rows. The dilation of the replaced term is a rank-two contraction with entries of degree two in that row. Lemma~\ref{lem:macroreplace} applies with $n=\lfloor m/2\rfloor$. Summing the $k$ replacements cancels the factor $1/k$.
\end{proof}

The converse is about exact summaries. It does not estimate a large moment tensor from data or control errors from rounding its entries.

\subsection{What the spectral bound can and cannot see}\label{sec:macroceiling}

Every term in $B_k$ is nondecreasing in $k$ since $\lambda_i+\lambda_j\le4$. Its limit admits the exact decomposition
\begin{equation}\label{eq:macroceiling}
 B_\infty
 =\sum_{\lambda_i+\lambda_j>0}
 \frac{\lambda_i\lambda_j}{\lambda_i+\lambda_j}(J'_{ij})^2
 =1-\frac14\sum_{\lambda_i+\lambda_j>0}
 \frac{(\lambda_i-\lambda_j)^2}{\lambda_i+\lambda_j}(J'_{ij})^2 .
\end{equation}
Here $J'$ is $J$ in the eigenbasis of $C$. Expand the numerator and use the unit row and column norms of $J'$ and $\tr C=2$. Equality $B_\infty=1$ holds exactly when $J$ commutes with $C$, equivalently when the cross moment vanishes, or $L=2$. At maximal loss, therefore, even the infinite-sample spectral bound reaches only half the population value. In the dual argument the parallelogram identity reads
\[
 \|(QX+Y)W\|_F^2=2\|ZW\|_F^2-\|(QX-Y)W\|_F^2 .
\]
Dropping the last term accounts for a potential loss. Equation~\eqref{eq:macroceiling} evaluates the ceiling exactly, without any hypothesis on a sample optimizer.

A different limitation appears even at small loss. In the two-coordinate construction of Theorem~\ref{th:curvemarginals}, take the original $C=C_t$ before adding full-rank noise. The first coordinate contributes zero to $S$. On the second, the eigenvalues $4t,2t$ are exchanged by $J$. Thus
\[
 B_k(C_t)=\frac{8(k-1)t^2}{2+3(k-2)t}.
\]
This lower bound has the correct order for the least visible law. The sharp leading coefficient depends on batch size.

\begin{proposition}[Lower envelope at the two-coordinate moment]\label{prop:macroenvelope}
For $t\downarrow0$, $k\ge2$ and $kt\to0$,
\[
 \inf_{C=C_t} L_k
 =(1+o(1))\,\frac{8(k-1)^2}{k}\,t^2
 =\left(\frac{2(k-1)}k+o(1)\right)B_k(C_t).
\]
The same result holds after additionally fixing both marginals to those in Theorem~\ref{th:curvemarginals}. In particular the leading coefficient agrees with $B_k$ for two rows and approaches twice $B_k$ for growing batches in this regime.
\end{proposition}

\begin{proof}
Any such law satisfies $x_1=y_1$ almost surely by its second moment. The unit norms imply $y_2=\pm x_2$. Assign zero second coordinates to the plus class. Put $u=x_2^2$ and $v=x_1x_2$. The specified moment gives
\[
 \E[u\ind_+]=2t,\qquad \E[u\ind_-]=t,\qquad
 \E[v\ind_+]=\E[v\ind_-]=0 .
\]
Let $A_\pm,V_\pm$ be the sums of $u,v$ over the respective batch classes. Maximizing separately over planar rotations and reflections gives empirical nuclear norm of the unnormalized cross sum equal to
\[
 \max_{\pm}\sqrt{(k-2A_\pm)^2+4V_\pm^2}.
\]
Indeed under a rotation the trace objective has cosine coefficient $k-2A_-$ and sine coefficient $\pm2V_-$, and a reflection interchanges the two classes. Using $1-\sqrt{1-z}\ge z/2$, the empirical loss is at least
\[
 \frac4{k^2}\min_{\pm}\{A_\pm(k-A_\pm)-V_\pm^2\}.
\]

Weight the batch law by $A_+A_-/[2k(k-1)t^2]$. For symmetric statistics this is equivalent to drawing one distinguished plus row with density $u\ind_+/(2t)$, one distinguished minus row with density $u\ind_-/t$, and the other $k-2$ rows normally, all independently. Denote expectation under this scheme by $\E_*$. Both $A_\pm$ are now positive. Put
\[
 U_\pm=A_\pm+V_\pm^2/A_\pm,\qquad
 R=\min\{(k-U_+)/A_-,(k-U_-)/A_+\}.
\]
The desired lower bound follows once $\E_*R\ge (1-o(1))(k-1)$. By Cauchy and $v^2=u(1-u)$, each $U_\pm$ lies between zero and its class count, at most $k-1$. Moreover, conditional on the distinguished opposite row,
\[
 \E_*U_\pm=1+(k-2)\E[u\ind_\pm].
\]
To verify this, average the distinguished position of that class uniformly among the $k-1$ remaining positions. Weighting the ordinary product law there by $A_\pm/((k-1)\E[u\ind_\pm])$ reduces the numerator to the expectation of $A_\pm^2+V_\pm^2$. Each diagonal term uses $u^2+v^2=u$ and all cross terms in $V_\pm^2$ vanish.

Write $T$ for the sum of $u$ on the undistinguished rows. Then $\max A_\pm\le1+T$, $\E_*T=3(k-2)t$. Thus
\[
 R\ge \frac{k}{1+T}-U_+-U_-,
\]
which proves the assertion for $k\to\infty$ and $kt\to0$.

For fixed $k$ let $H_\pm$ indicate that the distinguished $u$ in that class exceeds $1/(2k)$. On $\{T\le\sqrt t\}$, a class with $H_\pm=1$ satisfies $U_\pm=1+o(1)$ uniformly. Its additional $v$ sum has absolute value at most $\sqrt{kT}$ and its denominator is bounded below. A class with $H_\pm=0$ has $A_\pm<1/k$ for small $t$. Consequently
\[
 R\ge k-1-H_-(U_+-1)-H_+(U_--1)-o(1).
\]
Indeed a denominator from a small class gives a quotient at least $k$, while a denominator from a large class is at most $1+T$. Checking zero, one or two large classes gives the display. The displayed lower bound is bounded for fixed $k$, and $\Pp_*(T>\sqrt t)=o(1)$. The two correction expectations are $O_k(t)$ by the conditional identity. This proves the lower bound for fixed $k$ as well. The two cases cover every sequence by subsequences.

For the upper bound take law $P$ of Theorem~\ref{th:curvemarginals}, with common-row squared coordinate $q=2t/(1-t)$. No rare row gives zero loss. With exactly one rare row, the common class has $A_+=(k-1)q$ and $\E[V_+^2\mid\text{one rare}]=(k-1)q(1-q)$. Evaluating the reflection branch and expanding the square root gives conditional expected loss at most
$4q(k-1)^2/k^2+O(q^2)$, uniformly since its normalized squared deficit is $O(q)$. Multiply by $kt(1-t)^{k-1}$. At least two rare rows have probability $O(k^2t^2)$ and simple coordinate reflection costs at most $4q$ on those batches. This proves the matching upper bound with both marginals fixed.
\end{proof}

\subsection{Bounded inputs without unit normalization}\label{sec:macronorms}

For arbitrary paired observations with $\|x\|,\|y\|\le R_0$, $R_0>0$, retain the definitions of $L,L_k,C,S$. For $k\ge2$ the spectral comparison becomes
\begin{equation}\label{eq:macrobounded}
 L_k\ \ge\ \frac{k-1}{2}
 \sum_{i,j}\frac{S_{ij}^2}{2R_0^2+(k-2)(\lambda_i+\lambda_j)/2}
 \ \ge\ \frac{(k-1)L^2}{4R_0^2(2d+k-2)} .
\end{equation}
Indeed the zero diagonal of $W$ still gives \eqref{eq:moment1}, even if the diagonal of the Gram difference is nonzero. In \eqref{eq:moment2} the repeated-index contribution is now bounded above by $2R_0^2\|H\|_F^2$. The distinct-index term is unchanged. In the sign test use $\tr C\le2R_0^2$. The population inequality $L\le\|S\|_*$ still holds because the Procrustes formula starts at $\tr C$ in place of two. One may also take the maximum with $\E(\|x\|-\|y\|)^2$ by the reverse triangle inequality. The limiting spectral ceiling is $\tr C/2$. These statements extend to Borel laws with the same bound, since the population Gram operators act on the span in $L^2$ of the $2d$ coordinate functions, and all sampled expectations are bounded. The upper moment-diameter argument likewise scales by $R_0^2$ after rescaling both sides together.

\section{A sharp transition for relative accuracy}\label{sec:positive}

The ambiguity in the last section exploits rare directions. Let $A=\E xx^\T$ have rank $r$ and smallest positive eigenvalue $\lambda$. Write $\Lambda=\max_x x^\T A^\dagger x$ for the largest input leverage on the support. Necessarily $\Lambda\ge r$ by averaging. All logarithms are natural.

\begin{theorem}[Leverage threshold]\label{prop:positive}
Fix $0<a<1$. Let $r\to\infty$ and $\Lambda\ge r$ vary arbitrarily. Consider finite laws with those input parameters, $L>0$, allowing arbitrary ambient dimension. The worst-case relative gap $1-L_k/L$ satisfies
\[
 \sup_P (1-L_k/L)=
 \begin{cases}
  1-o(1), & k\le (1-a)\Lambda\log r,\\
  \Theta_a(\sqrt{\Lambda/k}), & k\ge (1+a)\Lambda\log r.
 \end{cases}
\]
The first assertion remains true even with $L/\lambda\to0$. Above the threshold, on sequences with $L/\lambda\to0$, the upper rate improves to $O_a(\Lambda/k)$ and this order is attained. The upper estimates also hold with input and output exchanged.
\end{theorem}

The theorem controls the expectation of the fitted cost. It does not control its variance. The comparison here is multiplicative in the location of the transition. The companion analysis~\cite{critical} gives the narrower window for this expected deficit. As $r\to\infty$ with $k/\Lambda-\log r\to c$, it reports a limiting supremum $1-\exp(-e^{-c})$. The one-batch question in Section~\ref{sec:ridge} is different. We first establish the upper bounds. The least eigenvalue of the sampled covariance determines when the argument can start. To recover the rate without an extra logarithm, we estimate a deviation on a fixed subspace selected by the population residual.

\subsection{Upper bounds above the threshold}

Rotate targets so identity is optimal and $M=\E yx^\T\succeq0$ by polar decomposition. This matrix is supported on the range of $A$ since it is symmetric and annihilates the kernel. Inverses and identity on input coordinates below are restricted to that range. Put $R=M-A=\E(y-x)x^\T$. Hats denote empirical averages. Let $Q$ minimize empirical loss, $\Delta=Q-I$, $U=\Delta A^{1/2}$ and
\[
 B=A^{-1/2}\widehat A A^{-1/2},\quad T=I-B,\;
 W=A^{-1/2}RA^{-1/2},\quad H=I+W,\;
 v=\|(\widehat R-R)A^{-1/2}\|_F .
\]
Here $H=A^{-1/2}MA^{-1/2}\succeq0$. The empirical gain $G$ of $Q$ over identity is nonnegative with $\E G=L-L_k$. Since $\Delta+\Delta^\T=-\Delta^\T\Delta$ and $R$ is symmetric, expanding the two losses gives
\begin{align}
 G &=2\langle\Delta,\widehat R\rangle_F-\tr(\Delta^\T\Delta\widehat A)
 \nonumber\\
   &\le \tr\big(U(T-H)U^\T\big)+2v\|U\|_F .\label{eq:gain}
\end{align}
Independence gives $\E v^2\le\Lambda L/k$ by bounding the second moment of $(y-x)x^\T A^{-1/2}$. We also have
\[
 \tr(AW^2)=\|RA^{-1/2}\|_F^2\le L,\qquad
 \E T^2\preceq(\Lambda/k)I .
\]
For the first inequality the coordinates of $A^{-1/2}x$ are orthonormal in the space of square-integrable functions. Apply Bessel's inequality to each coordinate of $y-x$. For the second, each whitened outer product $D$ has mean identity and $D^2\preceq\Lambda D$.

Choose $0<b<1-1/k$. On $B\succeq bI$, the first line of \eqref{eq:gain} gives
$0\le G\le-b\|U\|_F^2+2(\sqrt L+v)\|U\|_F$.
Thus $\|U\|_F\le2(\sqrt L+v)/b$. We next use the second line to bound $G$ more precisely. Take the \emph{fixed} spectral projection $P$ of $W$ onto eigenvalues below $-b/2$. We have $\tr(AP)\le4L/b^2$. On $I-P$ the compression of $T-H=-B-W$ is at most $-bI/2$. The cross blocks of $H$ vanish and the $P$ block of $-H$ is nonpositive. Consequently
\[
 G\le\langle UPT, U(P+2(I-P))\rangle_F+2v\|U\|_F
   \le2(w+v)\|U\|_F,\qquad w=2\|A^{1/2}PT\|_F ,
\]
where $\|\Delta\|_{\rm op}\le2$. Cyclicity of trace yields $\E w^2\le4(\Lambda/k)\tr(AP)\le16\Lambda L/(kb^2)$. Cauchy--Schwarz bounds the good-event contribution to $\E G/L$ by
\[
 \frac4b(1+4/b)\sqrt{\Lambda/k}\,(1+\sqrt{\Lambda/k}).
\]

On the bad event, $G$ is at most the empirical loss at identity. Condition on any one draw. Drop its positive semidefinite contribution to $B$ and apply matrix Chernoff \cite[Corollary 5.2]{tropp} to the other $k-1$ rows. The conditional bad probability is bounded uniformly by
\[
 p_b=r\exp\left[-\frac{k-1}{\Lambda}
      \phi\left(\frac{bk}{k-1}\right)\right],\qquad
 \phi(t)=1-t+t\log t .
\]
Multiplying each row loss by its own conditional bound and averaging gives bad contribution at most $Lp_b$ to $\E G$. This avoids dividing a tail probability by a possibly tiny $L$. For fixed $a$ choose $b$ so small that $(1+a)\phi(b)>1$. Then above the stated threshold, $p_b=O_a(\Lambda/k)$. Indeed, for $1/(1+a)<c<\phi(b)$ the exponent in absolute value is at least $ck/\Lambda$ for large $r$, and $(k/\Lambda)r\exp(-ck/\Lambda)$ tends uniformly to zero there.

When $L/\lambda\to0$, the estimate $\tr(AW^2)\le L$ implies $\|W\|_{\rm op}\le\sqrt{L/\lambda}<b/2$ eventually. In that case \eqref{eq:gain} gives $G\le-b\|U\|_F^2/2+2v\|U\|_F\le2v^2/b$ on the good event. The expected relative contribution is at most $2\Lambda/(bk)$. This proves both upper bounds.

\subsection{Attaining the rates above the threshold}

Use $n=r-1$ active axes, each of probability $1/\Lambda$, and a dummy axis with remaining probability $1-n/\Lambda$ matched to itself. Then the input rank is $r$, the maximum leverage is $\Lambda$ and $\lambda=1/\Lambda$. On each active axis first take $y=\pm x$ with a fair sign. The cross matrix is diagonal. If $S$ is the signed sum on one fixed active axis among $k$ draws, the relative gap is $\Lambda\,\E|S|/k$. Its variance is $k/\Lambda$ and its fourth moment is at most $k/\Lambda+3(k/\Lambda)^2$. Interpolation, $\E|S|\ge(\E S^2)^{3/2}/(\E S^4)^{1/2}$, gives a relative gap at least $(1+3k/\Lambda)^{-1/2}$.

Instead, when $x=e_i$ is active take $y=\cos\theta\,e_i\pm\sin\theta\,z_i$ with fair independent signs, using new orthonormal directions $z_i$ orthogonal to the inputs. Choose $\theta>0$ so small that $L=2n(1-\cos\theta)/\Lambda=o(\lambda)$. Empirical mean targets for distinct occupied inputs are orthogonal. The best fit points each input along its mean target. For an occupied axis with mean sign $b_i$ the improvement in average loss on it is
\[
 2\left(\sqrt{\cos^2\theta+\sin^2\theta\, b_i^2}-\cos\theta\right)
 \ge \sin^2\theta\, b_i^2 .
\]
Given a count $N_i>0$, $\E[b_i^2\mid N_i]=1/N_i$. Averaging gives the lower bound
\[
 1-L_k/L\ge \frac{1+\cos\theta}{2}\frac{\Lambda}{k}
          \left(1-(1-1/\Lambda)^k\right).
\]
This proves sharpness above the transition.
\subsection{A missing coordinate can absorb nearly all error}

\begin{proposition}\label{prop:coupon}
For any sequence $\Lambda\ge r\to\infty$ there are finite laws in dimension $r+1$ with input rank $r$, maximum leverage $\Lambda$, and $0<L\le\lambda/4$ such that $L_k/L\to0$ uniformly for $k\le(1-a)\Lambda\log r$ for every fixed $0<a<1$.
\end{proposition}

\begin{proof}
Let $n=r-1$, $\rho=n/\Lambda$, $p=r^{-2}$, $s=1/r$, $c=\sqrt{1-s^2}$. Use $n$ active coordinates, a dummy axis and one extra output direction $z$. Use the following mixture.
\begin{enumerate}
\item With mass $1-\rho$ take a dummy pair equal on both sides.
\item With mass $\rho(1-p)$ take a uniformly random active axis matched to itself.
\item With mass $\rho p$ take $x=w$ uniform on $\{\pm1/\sqrt n\}^n$ in the active coordinates and $y=cw+\sigma s z$ with an independent fair sign $\sigma$.
\end{enumerate}
The active covariance is $I_n/\Lambda$. The dummy eigenvalue $1-\rho$ is at least $1/\Lambda$. Thus the minimum positive eigenvalue and the maximum leverage are as required. The cross moment is positive semidefinite, so $L=2\rho p(1-c)\le1/(4\Lambda)$ for $r\ge3$.

Suppose the batch contains exactly one dense row and misses at least one active axis $j$ among the other draws. Rotate only the plane of $e_j,z$, choosing sine $\sigma s/w_j$ and positive cosine. This fixes every other row and matches the last coordinate of the dense target. The residual on that row has squared norm at most
\[
 2(1-c)^2+\frac{2}{n}(1-\sqrt{1-ns^2})^2\le 2(n+1)s^4 ,
\]
compared with identity loss $2(1-c)\ge s^2$. Use identity otherwise. After dividing expected gain by $L$, this gives
\[
 1-L_k/L\ \ge\ (1-2rs^2)(1-\rho p)^{k-1}
   \Pp(\text{some active axis missing}\mid\text{one dense draw}).
\]
Conditional on that draw's position the remaining draws are independent. Each hits a particular active axis with probability $(1-p)/[\Lambda(1-\rho p)]\le1/\Lambda$. The number missing has mean at least $n(1-1/\Lambda)^{k-1}$ and variance no larger than its mean, since distinct absence events have nonpositive covariance. The mean diverges in the stated range, and $k\rho p=o(1)$. The right side tends to one.
\end{proof}

This uses the classical coupon-collection obstruction to full coverage. Here a single missing axis can also absorb the error of a row supported on \emph{all} active coordinates. This proves the lower side of Theorem~\ref{prop:positive} and finishes its proof.

\smallhead{Finite check of the transition.}
Conditional on a unique dense draw, track the number $j$ of distinct active axes among the other draws. The chance of an increment is $(n-j)(1-p)/[\Lambda(1-\rho p)]$. Figure~\ref{fig:coupon} uses the resulting recursion. At $r=\Lambda=1024$, $k=5678$, the lower bound on the relative gap exceeds $.975$. At $k=8517$ the same lower bound is $.218$ to three decimals. Its decrease measures how this particular witness weakens. The upper theorem is needed to conclude convergence.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9cm,y=3.5cm,font=\footnotesize]
\foreach \y/\lab in {0/0,0.25/.25,0.5/.50,0.75/.75,1/1}{
 \draw[black!17] (0,\y)--(1,\y);
 \node[left] at (0,\y){\lab};
}
\foreach \x/\lab in {0/.5,.3/.8,.5/1,.7/1.2,1/1.5}{
 \node[below] at (\x,0){\lab};
}
\draw[black!28,dashed] (.5,0)--(.5,1);
\node[below] at (.5,-.14) {Batch size divided by $\Lambda\log r$};
\node[rotate=90] at (-.115,.5){Lower bound on $1-L_k/L$};
\draw[clay,dotted,line width=1pt] (0.0,0.808694)--(0.3,0.674317)--(0.5,0.488182)--(0.7,0.311613)--(1.0,0.135308);
\fill[clay] (0.0,0.808694) circle(1.6pt);
\fill[clay] (0.3,0.674317) circle(1.6pt);
\fill[clay] (0.5,0.488182) circle(1.6pt);
\fill[clay] (0.7,0.311613) circle(1.6pt);
\fill[clay] (1.0,0.135308) circle(1.6pt);
\draw[clay,dotted,line width=1pt] (1.04,0.83)--(1.12,0.83);\node[right,clay] at (1.12,0.83) {$r=16$};
\draw[pine,dashed,line width=1pt] (0.0,0.938461)--(0.3,0.839495)--(0.5,0.578051)--(0.7,0.313389)--(1.0,0.099758);
\fill[pine] (0.0,0.938461) circle(1.6pt);
\fill[pine] (0.3,0.839495) circle(1.6pt);
\fill[pine] (0.5,0.578051) circle(1.6pt);
\fill[pine] (0.7,0.313389) circle(1.6pt);
\fill[pine] (1.0,0.099758) circle(1.6pt);
\draw[pine,dashed,line width=1pt] (1.04,0.6499999999999999)--(1.12,0.6499999999999999);\node[right,pine] at (1.12,0.6499999999999999) {$r=64$};
\draw[navy,solid,line width=1pt] (0.0,0.994679)--(0.3,0.975234)--(0.5,0.626750)--(0.7,0.218492)--(1.0,0.030243);
\fill[navy] (0.0,0.994679) circle(1.6pt);
\fill[navy] (0.3,0.975234) circle(1.6pt);
\fill[navy] (0.5,0.626750) circle(1.6pt);
\fill[navy] (0.7,0.218492) circle(1.6pt);
\fill[navy] (1.0,0.030243) circle(1.6pt);
\draw[navy,solid,line width=1pt] (1.04,0.47)--(1.12,0.47);\node[right,navy] at (1.12,0.47) {$r=1024$};
\end{tikzpicture}
\caption{Loss hidden by a missing coordinate, for $\Lambda=r$. Points are finite lower bounds obtained by counting occupied axes, with batch sizes rounded to integers. Lines connect the computed points.}\label{fig:coupon}
\end{figure}

A separate check used 1,500 random five-dimensional populations of 24 paired rows. The gain identity held to $1.7\cdot10^{-15}$. Of 996 good events at $b=.35$, 516 gave a projection $P$ of rank strictly between zero and five. The block inequalities passed in every good event. These calculations test the algebra, not the asymptotic orders.
\section{When can one trust a single batch?}\label{sec:ridge}

Write $\widehat L_k$ for the optimized loss on one iid batch, so $\E\widehat L_k=L_k$. The bias in Theorem~\ref{prop:positive} and the variability of the loss at a fixed map are separate effects. For example, take a uniform input on $e_1,e_2$. Match the first axis exactly and independently reverse the second with probability $p<1/2$ when drawn. Then $\Lambda=r=2$, $L=2p$ and
\[
            \Pp(\widehat L_k=0)\ge (1-p/2)^k .
\]
Missing all reversals is possible far above the input leverage threshold. It also shows why an observed maximum residual of zero cannot certify that the population error vanishes.

\subsection{A ridge bound with separate error terms}

For $L>0$ choose any population optimizer $Q_*$, let $e=y-Q_*x$ and put
\[
        \kappa=\E\|e\|^4/L^2,\qquad
        \rho=\max\|e\|^2/L .
\]
These measures of residual concentration need not agree for different optimizers. Fix the optimizer before sampling. When $L=0$ every batch fits exactly. To avoid sensitivity to tiny eigenvalues, use the familiar ridge quantities~\cite{ridgeprior}
\[
 d_\gamma=\tr A(A+\gamma I)^{-1},
 \qquad \Lambda_\gamma=\max_x x^\T(A+\gamma I)^{-1}x,
 \qquad \gamma>0 .
\]
At $\gamma=0$ use the pseudoinverse. Let $P$ be the spectral projector of $A$ for eigenvalues strictly above $\gamma$, $A_s=PAP$ on its range and $x_s=Px$. Define
\[
 p=\rank P,\qquad \ell=\max_x x_s^\T A_s^{-1}x_s,\qquad
 \tau=\E\|x-x_s\|^2,\qquad q=\max_x\|x-x_s\|^2 .
\]
If $p=0$ take $\ell=0$. Eigenvalue comparison gives
\begin{equation}\label{eq:ridge-comparison}
 p\le2d_\gamma,\quad \ell\le2\Lambda_\gamma,\quad
 \tau\le2\gamma d_\gamma,\quad q\le2\gamma\Lambda_\gamma .
\end{equation}
Only the proof splits at a hard spectral cutoff. One can substitute all four smooth upper bounds into the certificate. In fixed dimension even unregularized leverage is finite for a fixed finitely supported law. The concern is its sensitivity to perturbations and low-probability rows.

\begin{theorem}[Single-batch certificate]\label{th:ridge}
Choose $0<b<1$, $0<\eta\le1$ and $0<\delta<1$. Put
\[
 u=\log(10/\delta),\qquad c_u=2+\sqrt{14}(1+\sqrt{2u}),\qquad
 T=\min\{q,(\exp(1)-1)\tau+q u/k\}.
\]
Assume $k$ satisfies both
\begin{align}
 k&\ge\frac{\ell}{\phi(b)}\big(\log\max(1,p)+u\big),
     \qquad \phi(b)=1-b+b\log b,\label{eq:ridge-cover}\\
 k&\ge \min\left\{
       \frac{e^u(\kappa-1)}{\eta^2},\
       \frac{[2(\kappa-1)+(2/3)\rho\eta]u}{\eta^2}
                         \right\}.\label{eq:ridge-resid}
\end{align}
Then with probability at least $1-\delta$,
\begin{align}
 (1-\eta)L-E_k&\le\widehat L_k\le (1+\eta)L,\label{eq:ridge-band}\\
 E_k&=4\sqrt{\tau L}+12\sqrt{2TL}+8T \nonumber\\
    &\quad+\frac{4c_u}{\sqrt b}(1+4/b)
           \sqrt{\ell L/k}\,(\sqrt{2L}+\sqrt T).\label{eq:ridge-err}
\end{align}
The result also holds with inputs and outputs interchanged.
\end{theorem}

For example, at fixed $b$ take $\eta$ a sufficiently small constant multiple of $0<\eps<1$ and impose~\eqref{eq:ridge-resid}. In addition it suffices that
\begin{equation}\label{eq:ridge-simple}
 k\gtrsim_b \Lambda_\gamma
       \left[\log\frac{2+2d_\gamma}{\delta}
                        +\frac{\log(10/\delta)}{\eps^2}\right].
\end{equation}
Then $|\widehat L_k-L|\le\eps L+C_b\gamma d_\gamma/\eps$ with confidence $1-\delta$. Indeed $q\le2\gamma\Lambda_\gamma$ and $T=O(\gamma d_\gamma)$ when $d_\gamma\ge1/2$. For $d_\gamma<1/2$ there are no strong directions, $\tau=q=1$ and $1\le2\gamma d_\gamma$. Use $2\sqrt{\tau L}\le c\eps L+\tau/(c\eps)$ and the analogous bound for $T$. Pure relative accuracy follows when $\gamma d_\gamma$ is sufficiently small compared with $\eps^2L$. The bound separates the logarithmic cost of coverage from precision after coverage. In particular, at $\gamma=0$ there is no extra $\log r$ multiplying $\Lambda/\eps^2$.

\begin{lemma}[A vector deviation on a restricted event]\label{lem:ridge-vector}
For independent copies $X_i$ of a vector in a finite Euclidean space with $\E\|X\|^2\le\sigma^2$,
\[
 \Pp\left(\left\|k^{-1}\sum_i X_i-\E X\right\|>
 c_u\sigma/\sqrt k,\quad \sum_i\|X_i\|^2\le3k\sigma^2\right)\le2e^{-u}.
\]
\end{lemma}
\begin{proof}
An independent copy of the sample has mean within $2\sigma/\sqrt k$ of the expectation and total squared norm at most $4k\sigma^2$ with joint probability at least $1/2$ by Markov. On the two indicated energy events the sum of squared paired differences is at most $14k\sigma^2$. The combined energy bound is invariant under independent swaps within each pair. Given the pairs, randomly swapping makes the difference of means a sum with independent fair signs. Its expected norm is at most $\sqrt{14}\sigma/\sqrt k$ by the second moment. A sign change alters the norm by at most twice the corresponding difference norm divided by $k$. The bounded differences inequality gives an upper tail at increment $\sqrt{28u}\sigma/\sqrt k$ of at most $e^{-u}$. Multiply by two for the independent copy. No independence from the restricted event is claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ridge}]
\smallhead{Fixed residual and omitted energy.}
Rotate the targets so $Q_*=I$, $M=\E yx^\T\succeq0$, $R=M-A=\E e x^\T$. Let $Z=k^{-1}\sum_i\|e_i\|^2$ and $\widehat\tau=k^{-1}\sum_i\|x_i-x_{s,i}\|^2$. Chebyshev or scalar Bernstein under~\eqref{eq:ridge-resid} gives $|Z-L|\le\eta L$ except with probability $2e^{-u}$. Also $\widehat\tau\le T$ except with probability $e^{-u}$ by the exponential moment at $1/q$ and the chord bound for the exponential on $[0,1]$, with a deterministic convention at $q=0$. We already have $\widehat L_k\le Z$.

Take an empirical optimizer $Q$, $\Delta=Q-I$, $\Delta_s=\Delta P$ and $\Delta_t=\Delta(I-P)$. Write $\|D\|_{\widehat A}^2=k^{-1}\sum_i\|Dx_i\|^2$. The triangle inequality gives
\[
    \|\Delta\|_{\widehat A}\le 2\sqrt Z,\qquad
    \|\Delta_s\|_{\widehat A}\le2(\sqrt Z+\sqrt{\widehat\tau}).
\]
Expand $G=Z-\widehat L_k=2\langle\Delta,\widehat R\rangle_F-\|\Delta\|_{\widehat A}^2$. Removing $\Delta_t$ costs at most
$4\sqrt{\widehat\tau Z}+4\sqrt{\widehat\tau}\,\|\Delta_s\|_{\widehat A}$ in an upper bound, since $\|\Delta_t\|_{\widehat A}\le2\sqrt{\widehat\tau}$. The off-diagonal population term $2\langle\Delta_s,(I-P)RP\rangle_F$ is bounded in magnitude by $4\sqrt{\tau L}$. Indeed transpose $R$ using its symmetry, so the omitted projector acts on $x$ in the expectation, then use $\|\Delta\|_{\op}\le2$. This last step does not require the tangent coordinates of $y$ to have small energy.

\smallhead{Information in the strong subspace.}
When $p=0$ the preceding estimates suffice. Otherwise let $z=A_s^{-1/2}x_s$, $B_s=k^{-1}\sum_i z_i z_i^\T$ and define on the strong range
\[
 U=\Delta A_s^{1/2},\quad W=A_s^{-1/2}PRP A_s^{-1/2},\quad
 V=I-B_s,\quad v=\|(\widehat R-R)P A_s^{-1/2}\|_F .
\]
We have $I+W\succeq0$, since $PMP\succeq0$, and $\tr(A_sW^2)\le L$ by the same orthonormal-coordinate argument as in Section~\ref{sec:positive}. Matrix Chernoff~\cite{tropp} and~\eqref{eq:ridge-cover} give $B_s\succeq bI$ except with probability $e^{-u}$. On this event $\|U\|_F\le2(\sqrt Z+\sqrt{\widehat\tau})/\sqrt b$. The remaining gain after the omitted terms is at most
\[
     \tr U(V-I-W)U^\T+2v\|U\|_F .
\]
Indeed $2\langle\Delta_s,PRP\rangle_F=-\tr UWU^\T$ by orthogonality of $Q$.

Take the fixed projector $D$ onto eigenvalues of $W$ below $-b/2$. Then $\tr(A_sD)\le 4L/b^2$. The compression of $-B_s-W$ to $I-D$ is negative and $I+W$ has zero cross blocks. As in~\eqref{eq:gain}, retaining only the terms with $D$ gives
\[
 \tr U(V-I-W)U^\T
 \le\langle UDV,U(D+2(I-D))\rangle_F
 \le 2w\|U\|_F,\qquad w=2\|A_s^{1/2}DV\|_F .
\]
All projectors used for the deviation bounds are determined by the population.

\smallhead{Two mean deviations.}
Apply Lemma~\ref{lem:ridge-vector} to $e z^\T$ with $\sigma^2=\ell L$. On $Z\le2L$ its empirical second moment is at most $2\ell L$, so $v\le c_u\sqrt{\ell L/k}$ except for another $2e^{-u}$ in probability. Next apply the lemma to $X=A_s^{1/2}D z z^\T$ with $\sigma^2=\ell\tr(A_s D)$. Indeed $\E\|X\|_F^2\le\sigma^2$ and $\|X\|_F^2\le\ell\sigma^2$ pointwise. The chance that its empirical second moment exceeds $3\sigma^2$ is at most
$\exp(-(3\log 3-2)k/\ell)\le e^{-u}$ by scalar Chernoff, with the zero case immediate. Thus
$w\le (4 c_u/b)\sqrt{\ell L/k}$ except for this event and another $2e^{-u}$. Adding the terms yields~\eqref{eq:ridge-err}. The union of all failures has probability at most $9e^{-u}$.
\end{proof}

\smallhead{Faster rates with a margin.}
When $W\succeq-bI/2$ the strong-space gain is at most
$-b\|U\|_F^2/2+2v\|U\|_F\le2v^2/b$. In~\eqref{eq:ridge-err} replace the entire last term by $2c_u^2\ell L/(bk)$. A sufficient condition is $L\le b^2\lambda_{\min}(A_s)/4$. Thus the additional strong-space sample requirement for precision becomes order $\ell u/\eps$ in this regime. The fixed-residual condition~\eqref{eq:ridge-resid} still applies.

\subsection{Three separate obstructions}

\smallhead{Precision after coverage.}
Take uniform coordinate inputs on $r$ axes with independent fair signs $y=\pm x$. For $Q_*=I$, $\kappa=\rho=2$. The relative deficit $F=1-\widehat L_k/L$ is $\sum_j|S_j|/k$ with $S_j$ the signed sum on axis $j$. The fourth-moment argument in Section~\ref{sec:positive} gives $\E F\ge(1+3k/r)^{-1/2}$, and $\E F^2\le r/k$ by Cauchy--Schwarz. For $k\ge r$ it follows that
\[
             \Pp\{F\ge\tfrac14\sqrt{r/k}\}\ge1/16
\]
by the second-moment inequality. The coverage requirement and a residual-variance bound alone cannot replace the term $\ell/\eps^2$ in general. For example take $k$ of order $r\log r$ with a large fixed multiplier and $\eps=r^{-1/4}$.

\smallhead{The price of discarding many weak directions.}
Let $0<t<1/2$, take $m$ orthogonal axes in addition to $e_0$, and draw a uniform $j\le m$ and two independent fair signs $\sigma,\xi$. Set
\[
       x=\sqrt{1-t}\,e_0+\sigma\sqrt t\,e_j,\qquad
       y=\xi e_j.
\]
Now $M=0$, $L=2$, $\rho\le2$ for $Q_*=I$, and for $\gamma=t$ both $d_\gamma$ and $\Lambda_\gamma$ are at most two. With probability at least $1-\binom{k}{2}/m$ all sampled axes are distinct. The map fixing $e_0$ and applying signs $\sigma\xi$ on these axes gives $\widehat L_k\le2-2\sqrt t$. One can let $m$ grow faster than $k^2$ even when $k$ exceeds any fixed polynomial in $1/t$. Consequently an additive price $O(\gamma)$ in a relative estimate with $\eps=o(\sqrt\gamma)$ is impossible in terms of these ridge quantities alone. The square-root interaction with omitted energy in~\eqref{eq:ridge-err} has the correct order here.

\smallhead{Only knowing a fourth moment.}
With $0<\delta,\eps\le1/16$ and $k\eps\ge32$, put $a=1/(k\eps)$, $\pi=2\delta/k$. Use $x=e_1$ always. With probability $\pi$ use $y=-e_1$, and otherwise use $y=(1-a/2)e_1\pm\sqrt{1-(1-a/2)^2}\,e_2$ with a fair sign. Then $Q_*=I$, $L=a+\pi(4-a)$ and
$\kappa-1=\pi(1-\pi)(4-a)^2/L^2\asymp\delta k\eps^2$.
Exactly one reversal has probability at least $2\delta(1-2\delta)$. Conditional on that event $Z-L=(1/k-\pi)(4-a)>2.6/k$. Let $\bar y$ be the average target. Since $\bar y_1>1/3$, the gain $2(\|\bar y\|-\bar y_1)$ has conditional expectation at most $3\E[\bar y_2^2\mid\text{one reversal}]\le3a/k$. With conditional probability at least $1-3a$ the gain is at most $1/k$. Since $\eps L<1.1/k$, the probability of relative overestimation beyond $\eps$ exceeds $\delta$. Thus the $1/\delta$ dependence for the ordinary sample mean under a variance constraint can persist after optimization. This example and the previous two concern different regimes. They do not establish one simultaneous minimax law for all parameters.

\subsection{An unavoidable error even with both catalogues}\label{sec:ridge-lower}

A different estimator could in principle undo the downward bias of the fitted loss. We now show why no estimator removes the additive term uniformly at a batch size controlled only by the displayed summaries. The testing argument uses the classical collision method for discrete uniformity~\cite{paninski,testing}. The construction embeds the two experiments into unit pairs while keeping the input spectrum summaries and residual ratios fixed.

\begin{theorem}[Cost of unresolved directions]\label{th:mixture}
Fix an integer $s\ge1$, $0<\eps\le1/8$ and $\gamma>0$ with $h=s\gamma\le16\eps^2$. For every $m\ge16$ there is a finite family in dimension $s(2m+2)$ with the same two marginal laws and
\[
 d_\gamma=\Lambda_\gamma=s(15/8-h),\qquad p=\ell=s,\qquad
 \tau=q=h,\qquad \rho=\kappa=1 .
\]
Here the last two ratios use a specified optimizer for each law. An estimator $D$ observes these summaries, both marginals and $k$ iid paired rows, but no optimizer or population cross moment. Write $U_k$ for the number of distinct cells in $k$ uniform draws from $sm$ cells. For every $0\le a<h/(16\eps)$,
\[
 \inf_D\sup_P \Pp_P\{|D-L(P)|>\eps L(P)+a\}
 \ \ge\ \tfrac12\E\,2^{U_k-k}
 \ \ge\ \tfrac12\left(1-\binom{k}{2}/(sm)\right).
\]
Thus the order $\gamma d_\gamma/\eps$ in the additive allowance cannot be reduced in this regime uniformly in dimension, even with constant residual length.
\end{theorem}

\begin{proof}
Let $L_0=h/(16\eps^2)\in[4h,1]$ and $v=(L_0-L_0^2/4-h)/(1-h)$. Then $L_0/2\le v<1$. Choose $0<\beta<1/2$ satisfying
\[
 \frac{\beta}{1+\beta}+\frac{1-\beta}{1+(1-\beta)/m}=\frac78 .
\]
The left side is larger at zero and smaller at $1/2$ than the required value. Take $s$ mutually orthogonal groups, each with orthonormal vectors $e_0,e_*,e_1,\ldots,e_m,f_1,\ldots,f_m$. Draw a uniform cell $(g,j)$, selecting group $g$ and index $j$. In its group put
\[
 x=\sqrt{1-h}\,e_0+\sqrt{\beta h}\,z e_*+\sqrt{(1-\beta)h}\,\sigma e_j,
 \qquad y=\sqrt{1-v}\,e_0+\sqrt v\,\xi f_j .
\]
Here $z,\sigma$ are independent fair signs independent of the cell. Under $P_0$, $\xi$ is a further independent fair sign. Under $P_b$, fix a sign $b_{gj}$ per cell and set $\xi=b_{gj}\sigma$. Both marginals are unchanged. Each input covariance block is diagonal with entries $1-h,\beta h,(1-\beta)h/m$ divided by $s$, with the last repeated $m$ times and zeros elsewhere. Only the first is strong. The squared coordinates give identical leverage at every row. Substituting $\gamma=h/s$ gives the stated summaries.

The population cross moment has only the common directions under $P_0$. Under $P_b$ it also pairs each $e_j$ with $b_{gj}f_j$. Fixing all $e_0$ and mapping those weak axes accordingly attains the nuclear norm, with identity on $e_*$ and orthogonal completion on unused axes. Use identity under $P_0$. In each case the residual length is constant. The two losses are
\[
 L_0=2-2\sqrt{(1-h)(1-v)},\qquad L_1=L_0-2\sqrt{(1-\beta)hv}.
\]
Here $L_1>0$ since $v>h$. Their gap is at least $\sqrt{hL_0}=h/(4\eps)$, whereas $\eps(L_0+L_1)+2a<h/(4\eps)$. The two success intervals are disjoint.

Give the two cases equal prior mass and in the second case draw the entire signing uniformly just once. Conditional on the cell sequence, the likelihood ratio relative to $P_0$ is $2^{k-U_k}$ if every repeated cell gives a consistent product $\sigma\xi$, and zero otherwise. Under $P_0$ consistency has conditional probability $2^{U_k-k}$. The optimal average testing error is therefore exactly $\E\,2^{U_k-k}/2$. Every successful estimate distinguishes the intervals. Restricting to all cells distinct yields the second inequality.
\end{proof}

The testing transition for this family can also be located exactly. As $n=sm\to\infty$, when $k/\sqrt n\to c<\infty$, the optimal average error tends to $e^{-c^2/4}/2$. Indeed put $A_i=\E 2^{U_i-i}$. Conditioning on the next cell gives
\[
 A_{i+1}=(1-i/(2n))A_i+\E[(i-U_i)2^{U_i-i}]/(2n).
\]
Since $\E(i-U_i)\le\binom{i}{2}/n$, the accumulated correction is $O(k^3/n^2)$. The leading product has the stated limit. This testing curve assumes the constructed family is known. It does not give a matching upper bound for estimating the loss of an arbitrary law at a specified ambient dimension.

\smallhead{Exact minimax error on this family.}
If the family is known, let $T=k-U_k$. The minimax failure probability over randomized estimators in Theorem~\ref{th:mixture} equals
\[
 \max_{0\le j\le k,\ j\ {\rm integer}}
 \frac{\E\min\{2^{-T},2^{-j}\}}{1+2^{-j}} .
\]
To see this, choose the null on inconsistent samples. Otherwise choose the alternative with probability $w_T$. The two errors are $\E[2^{-T}w_T]$ and $\E[1-w_T]$, the second the same for every signing. Report the selected loss. Conversely, for null prior probability $\pi$ and uniform signs otherwise, the minimum average error of any rule is $\E\min\{\pi 2^{-T},1-\pi\}$ by the likelihood ratio. The restricted rules achieve it for every prior weight by minimizing separately over $w_t$. Finite minimax applied to these two errors therefore gives the maximum over $\pi$, attained at a breakpoint $\pi=1/(1+2^{-j})$. This need not be the equal-prior error.

\smallhead{Removing the choice of optimizer.}
The same result holds for \emph{every} optimizer with $a\le h/(32\eps)$. Replace each pair of weak axes by a plane. Replace $\sigma e_j$ by a uniform vertex $u$ of a regular unit $14$-gon in that plane, and $\xi f_j$ by $R u$. Under the null, $R$ independently rotates by $3\pi/7$ or $-3\pi/7$ with equal probability. Under an alternative, fix one of these rotations in each cell. Both permutations preserve the vertices. In the defining equation for $\beta$ replace $m$ by $2m$ because the within-plane second moment is $I_2/2$. Use this new $\beta$ also in $L_1$. The input summaries stay fixed. The weak cross blocks now force every optimizer to act by identity on each plane under the null, since $c_0=\cos(3\pi/7)>0$, and by the fixed rotation under each alternative. Indeed on these blocks the cross moment is a positive scalar times the indicated isometry in the input-to-output convention. Every strong axis is also fixed. The unused directions are orthogonal to all targets. Hence the residual length is constant for every optimum. The two losses are $L_0-2c_0\sqrt{(1-\beta)hv}$ and $L_1$. Since $c_0<1/4$, their gap exceeds $3h/(16\eps)$ and the success intervals are disjoint. Each observed pair identifies the sign of its rotation. The likelihood calculation is unchanged.

\subsection{A certificate from fitted costs and spectrum}\label{sec:inversecert}

A different question starts with an upper confidence limit $U$ on $L_k$. Theorem~\ref{th:bound} gives $L\le2\sqrt{(2d+k-2)U/(k-1)}$. The following refinement adapts to low spectral mass without requiring an exact rank decision.

\begin{proposition}[Tail-adaptive inversion]\label{prop:ridge-inverse}
Fix $k\ge2$. Let $t_m(C)$ be the sum of the eigenvalues of $C$ after its leading $m$, for $0\le m\le d$. On $L_k\le U$,
\[
 L\le \min\left\{2,\ \min_{0\le m\le d}
       \left[t_m(C)+2\sqrt{\frac{2m+k-2}{k-1}\,U}\right],
                  \ 2\sqrt{\frac{2d+k-2}{k-1}\,U}\right\}.
\]
\end{proposition}
\begin{proof}
Let $\Pi$ project onto the leading $m$ eigenvectors of $C$. The matrix $S-(I-\Pi)S(I-\Pi)$ has rank at most $2m$. Its nuclear-norm approximation error is at most $t_m(C)$ by the product bound for two Frobenius norms and $\|J\|_{\op}=1$. Thus the singular values of $S$ after the first $2m$ sum to at most $t_m(C)$. In~\eqref{eq:duality} take $H$ equal to $\sign S$ on the leading $2m$ absolute eigenvalues and zero elsewhere. The denominator is at most $4m+2(k-2)$ since $H^2\preceq I$. This bounds the sum of those leading singular values as claimed, using $L\le\|S\|_*$. At $m=0$ use just the tail bound.
\end{proof}

\smallhead{How to use these limits.}
For $n$ independent batches the optimized costs lie in $[0,2]$, by the Procrustes formula. Their mean plus $\sqrt{2\log(1/\alpha)/n}$, capped at two, is a one-sided $1-\alpha$ upper limit $U$. A separate pilot may choose any rank-$m$ projectors $\Pi_m$, for instance from its empirical $C$. On a fresh holdout of $N$ rows, average $\|(I-\Pi_m)z\|^2$ for each of $D$ chosen cutoffs. Add $\sqrt{2\log(D/\alpha')/N}$ to each average. The results simultaneously upper bound the true tails with probability at least $1-\alpha'$ by Hoeffding and the variational property of leading eigenvectors. Use those upper limits before minimizing in Proposition~\ref{prop:ridge-inverse}. A union bound gives total failure probability at most $\alpha+\alpha'$. The confidence statement uses independent batches within the first average, and a holdout independent of projector selection. Overlapping batches from one finite sample need a separate sampling argument.

\smallhead{What can be plugged in.}
For a fixed weighted catalogue, calculate $Q_*$ by the polar decomposition of $\sum_i p_i y_i x_i^\T$. Use its row residuals for $\kappa,\rho$, and the input eigendecomposition for~\eqref{eq:ridge-comparison}. Compute~\eqref{eq:ridge-cover}--\eqref{eq:ridge-err} for each candidate cutoff, including zero. The tightest predicted band chosen \emph{before} drawing fresh batches is valid conditionally for resampling from that catalogue. The same procedure can try the reverse direction. Report an inconclusive result when no band meets the target. Catalogue maxima are not valid population upper limits without a support assumption. A rare unseen reversal already defeats that substitution. For an unknown population, the previous independent-batch inversion is an alternative. It bounds $L$ without claiming the realized batch approximates it. With all weighted pairs in hand $L$ itself is directly computable. The point of a ridge calculation there is to assess \emph{future batch sizes}. Estimating the population shape distance from limited observations, as in~\cite{shape,harvey}, is a different goal.

\subsection{Uniform and orientation certificates on a catalogue}

One weighting can hide an arbitrarily bad row. For a uniform guarantee on a given catalogue, use all row constraints as in Lemma~\ref{lem:polar}. Here is a directly checkable primal and dual certificate. For any weights $p$ and any contraction $T$, set
\[
     a(p)=2-2\left\|\sum_i p_i y_i x_i^\T\right\|_*,
       \qquad b(T)=\max_i 2(1-y_i^\T T x_i).
\]
Then
\[
         a(p)\le u_\infty^2
            \le \max_i\|Qx_i-y_i\|^2\le 2b(T),
\]
where $Q$ is an orthogonal polar factor of $T$. Optimize $b(T)$ with linear row inequalities and the positive semidefinite constraint
$\left(\begin{smallmatrix}I&T\\T^\T&I\end{smallmatrix}\right)\succeq0$.
Lemma~\ref{lem:polar} gives $\min b(T)=\max a(p)$. Even approximate solutions give certificates by substituting feasible witnesses and evaluating the returned map. In particular a numerically obtained $T$ may be divided by $\max(1,\|T\|_{\op})$ before testing it.

One can also use only ordinary weighted Procrustes fits. Start with uniform weights on $n$ rows. At step $t$ take an optimal $Q_t$ under $p_t$ and multiply weights by $\exp(\eta f_i(Q_t))$ before normalizing, where $f_i(Q)=2(1-y_i^\T Qx_i)$. For $m$ steps put $\bar T=m^{-1}\sum_t Q_t$. Then
\[
 b(\bar T)\le m^{-1}\sum_t a(p_t)+
                    \frac{\log n}{\eta m}+2\eta.
\]
Indeed bound the log change in total unnormalized weight at each update by $\eta a(p_t)+2\eta^2$ using Hoeffding's lemma on $[0,4]$. A single row lower bounds the final total. This proves the claim by linearity. The gap is $O(\sqrt{\log n/m})$ with the minimizing step size for $n>1$. If desired, use the batch-based upper limits at the queried weights with fresh samples and a union bound. The exact contraction certificate itself uses no sampling.

\smallhead{A tolerance test for unoriented lines.}
Consider the finite-list loss
\[u_{\rm line}=\min_{Q\in O(d)}\max_i\min_{\xi_i=\pm1}\|Qx_i-\xi_i y_i\|.\]
For a proposed tolerance $a\ge0$, form for each pair the set of allowed signs
\[
   E_{ij}=\{s\in\{-1,1\}: |x_i^\T x_j-s y_i^\T y_j|\le2a\}.
\]
If some $E_{ij}$ is empty, reject the tolerance. Keep a signed edge when the set is a singleton. Every fit of error at most $a$ must obey $\xi_i\xi_j=s$ on every kept edge by telescoping the two inner products. Thus a negative cycle is a verifiable witness that $u_{\rm line}>a$. Check short cycles first if useful, then propagate signs along a spanning forest and test all non-tree edges. This is the noisy necessary-condition version of the real cycle criterion~\cite{chien}. It takes linear time in the graph size after computing the inner products.

If consistent, fix one overall sign and try all $2^{c-1}$ remaining choices of component flips for $c$ graph components, signing targets accordingly. For each use the contraction program above. If every dual value exceeds $a^2$, reject $a$. Otherwise a primal value at most $a^2$ returns a map with error at most $\sqrt2 a$. With approximate solvers, use the same witness inequalities and allow an inconclusive outcome. The enumeration can be expensive for a disconnected graph. Finding a single feasible witness still gives an upper bound without exhaustive search.

Checking triangles and quadrilaterals alone misses a concrete obstruction. Let the two Gram matrices be $I+\frac14 A$ and $I+\frac14 A'$ where $A$ is the adjacency matrix of a five-cycle and $A'$ negates one edge symmetrically. Both matrices are positive definite by strict diagonal dominance and have unit diagonal. Every proper induced subgraph is a forest and admits an exact signed fit. Yet the full forced cycle is negative for all $a<1/4$, proving $u_{\rm line}\ge1/4$. Passing a short-cycle check cannot by itself certify a global map.

\section{Finite checks and trained representations}\label{sec:curvechecks}

The downward bias of empirical shape distance is well documented \cite{shape}. We ask how closely the bounds in Theorem~\ref{th:bound} track the expectation of the optimized loss. As a large-sample comparison put $M_0=\E xy^\top$ and use
\[
 F_k=\max\left\{0,L-2\sqrt{d(1-\|M_0\|_F^2)/k}\right\}\le L_k .
\]
Indeed, the sample cross moment has mean squared Frobenius error $(1-\|M_0\|_F^2)/k$ and nuclear error at most $\sqrt d$ times Frobenius error. All bounds here use population quantities.

\smallhead{Finite populations.}
For each of twelve stratified splits of the 1,797 scikit-learn digits, train two classifiers independently on disjoint sets of 600 images each. Both use hidden widths 64 and 32 and L-BFGS, one with $\tanh$ and the other with ReLU. Center each rotated penultimate representation on a separate disjoint set of 128 calibration images, then scale each evaluation row to unit length. The remaining 341 images define the uniform population. A control cyclically shifts the second list by one row, preserving its marginal. Mean population losses were $0.19315$ for paired rows and $1.76371$ after the shift.

\begin{center}\small
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
&\multicolumn{3}{c}{Paired}&\multicolumn{4}{c}{Shifted}\\
\cmidrule(lr){2-4}\cmidrule(l){5-8}
$k$ & $L_k$ & Spectral & Dimension & $L_k$ & Spectral & Dimension & $F_k$\\
\midrule
2    & .01512 & .01239 & .00015 & .11196 & .08888 & .01215 & .00000\\
4    & .04108 & .02996 & .00043 & .30534 & .21833 & .03536 & .00000\\
8    & .07900 & .05184 & .00094 & .58715 & .37879 & .07778 & .00000\\
16   & .12272 & .07542 & .00181 & .90860 & .54495 & .14959 & .00000\\
32   & .15449 & .09746 & .00311 & 1.18739 & .68938 & .25652 & .00000\\
64   & .17290 & .11569 & .00472 & 1.39565 & .79748 & .38892 & .35135\\
128  & .18264 & .12951 & .00630 & 1.53903 & .86974 & .51993 & .76502\\
256  & .18782 & .13950 & .00756 & 1.63297 & .91461 & .62374 & 1.05753\\
512  & .19040 & .14667 & .00840 & 1.69117 & .94149 & .69247 & 1.26437\\
1024 & .19172 & .15192 & .00888 & 1.72478 & .95753 & .73272 & 1.41062\\
\bottomrule
\end{tabular}

\smallskip\parbox{.96\linewidth}{\footnotesize
Means over splits. The $k=2$ expectation averages all ordered pairs including repeats. Larger batches use 384 independent paths per split, sampling with replacement and sharing prefixes across sizes and indices across conditions. The largest conditional Monte Carlo standard errors of the reported means were $0.000394$ paired and $0.00242$ shifted, rounded up. The paired $F_k$ was zero throughout.}
\end{center}

The ratio of the mean spectral bound to the mean fitted cost ranged from $61.5\%$ to $82.0\%$ for paired rows and from $55.5\%$ to $79.4\%$ for shifted rows. On shifted data $F_k$ overtook the spectral bound at 256 on this grid. At $k=2$, $62.7\%$ of simulated paired batches fell \emph{below} their own population's spectral bound on the mean. The splits reuse one dataset. These checks address neither the accuracy of a classifier nor the out-of-sample cost of a particular fitted map.

\smallhead{A rare conflict.}
In a separate finite check, take $x=y=e_1$ with probability $1-t$ and $x=e_2,\ y=\pm e_2$ with equal conditional chances otherwise. If $N_+,N_-$ count the two rare signs then the optimum is $4\min(N_+,N_-)/k$. It vanishes with probability $2(1-t/2)^k-(1-t)^k$. At $t=0.001$ and $k=512$ this is $94.90\%$, despite $L_k=0.0004041$ from the recurrence for the lazy random walk $N_+-N_-$. Thus even the sign of the batch loss can be misleading.

\smallhead{Replication.}
The accompanying reproducibility archive includes the encoder, seeds 975101--975112, finite-population second moments and simulation paths. Direct residuals checked 176 sampled fits to within $1.2\cdot10^{-15}$. A separate Sylvester solve agreed with the spectral formula to within $5.4\cdot10^{-15}$. After the main experiment, small enumerations checked the fourth-moment identity and the two couplings of Theorem~\ref{th:curvemarginals}.

\section{Two frozen language encoders}\label{sec:paired}

How much misalignment can an apparently stable small-batch cost hide? We evaluated two 512-dimensional models on exactly the same text. At 64 examples the optimized squared loss was between $8.23\%$ and $9.64\%$ of the catalogue optimum from the fifth through the 95th empirical percentiles. The problem here was systematic underestimation even on a typical batch.

\subsection{Matched finite population}
Use the final checkpoints of Pythia-70M and Pythia-70M-deduped~\cite{pythia}. Join WikiText-2 raw test lines~\cite{wiki} with newlines in file order. Apply the shared GPT-NeoX tokenizer without special tokens and use the first 2,048 disjoint windows of length 96. We take the last hidden vector at the final position in each window, with no state carried between windows. One NVIDIA A100-SXM4-40GB evaluated both frozen encoders in float32. We saved unit rows in binary16. The maximum Euclidean change at that rounding step was below $2.28\cdot10^{-4}$. In double precision restore unit length, subtract each encoder's catalogue mean and normalize each row once more. These fixed catalogue transforms are shared by all resamples.

The estimand is the cost of aligning the resulting two finite matrices. The catalogue optimum was $L=.524255$. Keeping unit rows without centering gave $.006156$. A fixed permutation of the second encoder's centered rows gave $1.344542$. Thus preprocessing and pairing both matter. The two models are related. No effect of a training intervention or claim of generalization to fresh text is identified by this comparison.

\smallhead{Sampling.}
Within each population use 96 independent paths drawn with replacement and nested prefixes $k=16,32,\ldots,8192$ in powers of two. Remove the 21 highest input ridge-leverage rows at $\gamma=.05/d$, or the same number chosen uniformly without replacement, in two additional populations. Neither transform is refitted. Redraw removed indices uniformly from the retained set to couple the paths. The deletion arms restart the same replacement stream. The resulting triples need not be independent across path numbers, so we compute Monte Carlo errors only within populations. For each population call a size adequate in this experiment if at least $90\%$ of paths have relative error at most $20\%$ there and at every larger grid point, evaluating the fraction separately at each size. Use that population's own $L$. These thresholds were specified before examining the model outputs. Monte Carlo errors below refer to resampling the fixed rows. They do not measure variation across models or corpora.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{experiment/encoder.pdf}
\caption{The mean and the narrow shaded fifth-to-95th percentile range use the original catalogue. The dotted marker is $\Lambda_\gamma\log d_\gamma$, a coverage diagnostic. After removing the top 21 input rows, one previously unexceptional direction has a much larger score. Each dot on the right represents a retained row.}
\label{fig:backbones}
\end{figure}

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Population & $L$ & $d_\gamma$ & $\Lambda_\gamma$ & $\Lambda_\gamma\log d_\gamma$ & $\kappa$ & $\rho$\\
\midrule
All pairs&.52426&448.61&714.37&4362&1.044&1.972\\
High scores removed&.51976&447.90&879.45&5369&1.042&1.771\\
Random removal&.52356&448.50&712.43&4350&1.044&1.957\\
\bottomrule
\end{tabular}
\end{center}

No path met the relative criterion at $k=1024$. All 96 met it at $2048,4096,8192$ for each population. Thus the first adequate grid point was 2048 throughout. The largest improvement of the mean ratio from removing the high scores was $0.00226$ or less. For the full population, varying $\gamma d$ over $0,.005,.05,.5,5$ gave the diagnostic values $5194,5084,4362,2084,351$ respectively. The last choice ignores more input energy. Theorem~\ref{th:ridge} with $\delta=.05,b=.4$ and the primary ridge choice needs at least 41,090 draws just for its coverage inequality on the full catalogue. Its confidence band is therefore the trivial $[0,2]$ at every tested size. The finite experiment reaches useful precision much earlier than this sufficient guarantee.

\subsection{Why filtering can expose a larger score}
Let $T$ be removed indices from $N$ rows, $q=1-|T|/N$, $U=X_T/\sqrt N$ with observations stored as rows, and $B=A+q\gamma I$. The retained ridge covariance is $(B-U^\T U)/q$. By the matrix inversion lemma the new score of any retained vector $x$ is
\[
 q x^\T B^{-1}x+
 q\,w^\T(I-UB^{-1}U^\T)^{-1}w,\qquad w=UB^{-1}x .
\]
This correction is nonnegative. With $\gamma>0$ the inverse exists. At zero-based index 517, the original score was $637.05$, below the previous maximum. The two new terms were $631.19$ and $248.26$, explaining the new maximum $879.45$. The formula agreed with direct recomputation within $5\cdot10^{-10}$ on every retained row of both deletion controls. This decomposition and a second centering check were added after inspecting the data. Recomputing the means of the already centered unit rows within each retained set, then subtracting and normalizing again, gave maxima $780.18$, $1194.32$ and $774.41$ for all rows, high scores removed and random removal respectively.

The effect can be arbitrarily large across catalogues. Let $N$ be a large multiple of 100 in dimension two. Take $N/100$ copies of $e_1$, one copy of $(e_1+e_2)/\sqrt2$, and the remainder $e_2$. Before deletion, at $\gamma=0$ the three scores tend to $100,(100+100/99)/2,100/99$. Removing the top one percent therefore deletes exactly the copies of $e_1$. In the retained list the mixed vector alone spans a direction modulo $e_2$ and has score $.99N$, by inversion in this two-vector basis. The divergence persists, for example, at $\gamma=N^{-2}$, since the least retained eigenvalue is of order $1/N$. A fixed positive ridge caps all scores at $1/\gamma$. The example concerns input geometry. It implies no fixed change in the residuals.

\subsection{Cost bounds and estimates of the global optimum}
\smallhead{A moment comparator.}
We independently implemented a blocked version of Pospisil et al.~\cite[Section 3.3 and Appendix C, equations 61--66]{shape}. For each matched iid batch let $s$ be the leading singular value of its empirical cross moment. Partition the draw positions into independent blocks of at most 64. In a block of length $b$ let $U_x,U_y$ be the strictly upper triangular parts of its two row Gram matrices. For $1\le j\le7$ average
\[
 \frac{\langle(U_xU_y)^{j-1}U_x,U_y\rangle_F}{\binom{b}{2j}}
\]
over blocks to obtain $W_j$. Increasing positions denote independent draws, even when catalogue identifiers repeat. Before scaling these are unbiased estimates of the corresponding sums of $2j$th powers of population singular values. Estimate the covariance $V$ of $(W_j/s^{2j})_j$ by 50 resamples of block length from the batch, using independence to scale to the block average and keeping $s$ fixed. Choose a zero-intercept degree-seven polynomial $p(t)=\sum_j a_j t^j$ minimizing
\[
      a^\T V a + d^2 \max_{t\in\{0,1/499,\ldots,1\}}
                         |p(t)-\sqrt t|^2 .
\]
Return $2-2s\sum_j a_j W_j/s^{2j}$ projected onto $[0,2]$, with value two at zero scale. The degree, normalization and omission of the constant follow the authors' neural-network example. Blocking reduces computation and can increase variance. The scale, coefficients and clipping are data-dependent, so the final estimator has no general unbiasedness guarantee. This comparator estimates the population cost $L$. The fitted-cost curves and their lower bounds describe $L_k$ instead.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{experiment/bounds.pdf}
\caption{Two different comparisons on the same 96 paths. On the left the observed mean is compared with two population lower bounds. The dotted line is $B_\infty\le1$. On the right both estimators target $L$. Error bars on the moment means show $1.96$ Monte Carlo standard errors. The right panel's dashed horizontal line is the exact catalogue loss.}
\label{fig:predict}
\end{figure}

\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$k$ & Mean fit & MC s.e. & $B_k$ & $F_k$ & Moment mean & Moment s.e.\\
\midrule
64   & .04692& .00023& .0398& .0000&1.24893&.00835\\
256  & .15262& .00034& .1063& .0000&1.13312&.01998\\
1024 & .36367& .00040& .2110& .0000&1.07587&.04955\\
2048 & .43896& .00029& .2647& .0000&1.08470&.05406\\
8192 & .50194& .00015& .3435& .0259&1.09695&.05666\\
\bottomrule
\end{tabular}
\end{center}

Here $B_\infty=.39589$. Even at the largest size the spectral bound is informative while the dimension-based large-sample correction is severe. A direct Bures calculation from normalized sample Grams~\cite{harvey} agreed with the fitted cost within $3.1\cdot10^{-9}$ on the first eight paths at the first five sizes. These are two representations of the same optimized cost.

The plug-in estimator had smaller observed root mean squared error for $L$ than the blocked moment estimator at every size. At 8192 the two errors were $.02236$ and $.79557$. The latter clipped 16 of 96 values. As a sensitivity analysis, on the first 24 paths we also used a single full block at 128 and 256. The corresponding moment means were $1.136$ and $1.059$, versus $1.170$ and $1.063$ in the blocked run on those paths. This diagnostic does not evaluate the unblocked method at larger sizes. Degree, spectrum, clipping and moment variance all affect the comparison. A general ranking of estimators cannot be inferred from this one pair of encoders.

\section{What changes when only lines are measured?}\label{sec:line}

We prove Theorem~\ref{th:line}. The positive guarantee and the obstruction use the same combinatorial observation but different notions of dimension. One controls the size of an independent subset by rank. The other encodes many sign constraints in a small number of coordinates while preventing arbitrary linear mixtures from satisfying them.

\subsection{The comparison graph and the perfect threshold}

The pair condition implies $|x_i^\T x_j|=|y_i^\T y_j|$. Give each nonzero off-diagonal inner product an edge in a graph on row indices. Its sign is
\[
 s_{ij}=(y_i^\T y_j)/(x_i^\T x_j).
\]
A set is balanced when every cycle in its induced graph has positive sign product. Equivalently $s_{ij}=b_i b_j$ on its edges for signs $b_i$. Propagate signs down a spanning forest to see this equivalence. Thus balance is precisely equality of the two Gram matrices after signing targets, which gives an orthogonal fit by extending the isometry of their spans. This is the real cycle criterion \cite{chien}. The local hypothesis excludes all negative cycles of length at most $k$.

A shortest negative cycle is chordless, since a chord splits it into cycles of opposite parity of sign products. In the principal determinant on its vertices, every permutation contributing a nonzero term uses only fixed points and transpositions, except for the two directions around the whole cycle. Thus the two Gram determinants differ in absolute difference by four times the product of the absolute inner products along the cycle. The difference is nonzero. If its length exceeded $d$ both determinants would vanish by rank. This proves the perfect threshold, also implicit in principal-minor reconstruction \cite{dpp}.

For a given comparison graph, the minimum over probability weights of the maximum weight of a balanced subset is the reciprocal of the fractional balanced chromatic number. Indeed the dual linear program maximizes total nonnegative vertex weight subject to each balanced set having weight at most one. Normalize by total weight in one direction and scale by the heaviest balanced-set mass in the other. This observation uses exact fits only. We next need bounds uniform over graphs and, for the obstructions, over all approximately successful contractions.

\subsection{A guaranteed fraction independent of list length}

Every independent set has size at most $d$ since the associated inputs are orthogonal. In any induced subgraph a ball of graph radius $t$ is balanced if $2t+1\le k$. A shortest-path tree from its center propagates signs and an incompatible edge would give a negative cycle of length at most $2t+1$. For $3\le k\le64$, the radius-one balls about a maximal independent set cover the vertices, so a ball of weight at least $1/d$ suffices. This is at least $e^{-384\tau}$ since $k\log d/\log(ed/k)\le 64\log64$ in that range.

For $k>64$ put $s=\lfloor k/32\rfloor\ge k/64$. Drop zero weights. Keep any balanced component. In an unbalanced component of current weight $w$ choose a maximal family of centers at pairwise distance greater than $4s+1$. Each radius-$s$ ball contains a geodesic of length $s$, for otherwise the entire component would be balanced. Alternate vertices of this path are independent. Distinct such balls have no edges between them. Consequently there are at most $2d/s$ centers.

By maximality the radius-$(4s+1)$ balls cover this component. Choose a center with ball mass $M(4s+1)\ge ws/(2d)$, writing $M(t)$ for the mass at radius $t$ or less. Some $4s+1\le t\le8s$ has
\[
 \frac{M(t+1)}{M(t)}\le(2d/s)^{1/(4s)}\le\exp(16\log(128)\,\tau)
\]
by multiplying the ratios. Retain the balanced radius-$t$ ball and discard the next layer. Recompute components and distances on the remaining vertices. There are no edges between this ball and any later retained vertex. Thus all retained pieces together are balanced. Each removal retains at least an $e^{-384\tau}$ fraction of what it removes, proving the lower guarantee.

\subsection{An explicit noise allowance}\label{sec:noisyline}

\begin{theorem}[Noisy line observations]\label{th:noisyline}
Let $3\le k\le d$ and $\tau=\log(ed/k)/k$. Suppose each nonempty subset $S$ of at most $k$ rows has an orthogonal fit of its lines with
\[
 \max_{i\in S}\min_{\sigma=\pm1}\|Qx_i-\sigma y_i\|\le t,
 \qquad 0<t\le1/(6\sqrt d).
\]
There is a single orthogonal $Q$ and a set of weight at least $e^{-C\tau}$ on which
\[
 |y_i^\T Qx_i|\ge 1-8\sqrt{2d}\,t .
\]
In particular if the squared local projector error in operator norm is at most $\eta$ with $0<\eta\le1/(72d)$, take $t=\sqrt{2\eta}$. For $\eta=o(1/d)$ the guaranteed score tends to one. For each fixed $\sqrt3/2<h<1$ the original upper examples are still admissible, so the order of the exponent is unchanged for $3\le k<d$ when $\eta\le c_h/d$, for example $c_h=(1-h)^2/256$.
\end{theorem}
\begin{proof}
Keep an edge when $|x_i^\T x_j|\ge3t$, giving it the sign of $(x_i^\T x_j)(y_i^\T y_j)$. A local fit changes signed inner products by at most $2t$, so on these edges the output inner product is nonzero and the relative sign is forced. In particular every cycle of length at most $k$ has positive product.

Any independent set of size $m$ has input Gram trace $m$, rank at most $d$ and squared Frobenius norm at most $m+9t^2m(m-1)$. Thus
\[
 m\le\frac{d(1-9t^2)}{1-9dt^2}\le4d/3 .
\]
This is the Welch bound~\cite{welch}. The ball argument just given uses only a bound on independence number and the exclusion of short negative cycles. With $2d$ in place of $d$ it therefore gives a balanced induced set of weight at least $e^{-C\tau}$, since $\log(2ed/k)\le(1+\log 2)\log(ed/k)$.

Orient the targets by a balancing assignment on that entire set. On each retained edge the signed Gram gap is at most $2t$. Off the edge set the input magnitude is below $3t$ and the output magnitude is at most $5t$ by a two-row fit. The resulting signed Gram gap is at most $8t$ even between different retained pieces. For every probability weighting supported on this set, the weighted Gram difference has Frobenius norm at most $8t$ and rank at most $2d$. The Powers--St\o rmer bound from Theorem~\ref{th:bound} gives $L\le8\sqrt{2d}\,t$ for those weights. Lemma~\ref{lem:polar} gives squared uniform error at most twice this value. Taking inner products proves the result. The conversion from projectors uses $2(1-|a|)\le2(1-a^2)$ for $a=y_i^\T Qx_i$.
\end{proof}

This argument establishes a sufficient noise scale. A failure of the packing estimate above that scale need not imply a statistical obstruction. The conclusion also concerns scores below one. An arbitrarily accurate approximate fit need not give an exact match on the same rows.

\section{When local fits conceal global failure}

\subsection{A graph construction at high correlation}

Start from a simple signed graph on at most $d$ vertices, with edge signs $\sigma_i$. For each edge $i=uv$ choose incidence signs $b_{ui},b_{vi}$ with product $\sigma_i$ and set
\[
 x_i=(e_u+e_v)/\sqrt2,\qquad y_i=(b_{ui}e_u+b_{vi}e_v)/\sqrt2 .
\]
A forest of edges always admits a diagonal orthogonal line fit. More generally a vertex signing satisfying $a_u a_v=\sigma_i$ on certain edges gives an exact fit on them. This is the familiar relation between edge frustration and vertex removal on a signed line graph \cite{belardo}.

\begin{lemma}\label{lem:incidence}
For $\sqrt3/2<h\le1$ the best weight of rows with absolute score at least $h$ under a contraction equals the best weight of edges satisfied by a vertex signing.
\end{lemma}
\begin{proof}
Orient the targets of the successful rows to make the scores positive. Suppose two incident successful rows disagree in their oriented signs at the common vertex. Then $x_i^\T x_j=1/2$ but $\tilde y_i^\T\tilde y_j=-1/2$ for their oriented targets. Adding and subtracting gives
\[
 2h\le\tilde y_i^\T T x_i+\tilde y_j^\T T x_j
 \le\tfrac12\left(\|\tilde y_i+\tilde y_j\|\|x_i+x_j\|
      +\|\tilde y_i-\tilde y_j\|\|x_i-x_j\|\right)=\sqrt3 ,
\]
a contradiction. The oriented signs therefore give one signing of all incident vertices. Assign the unused vertices arbitrarily. The diagonal construction proves the reverse.
\end{proof}

\smallhead{The range $\tau\le256$.}
We give the counting details because the dimension parameter counts vertices while performance is measured on edges. The strategy of subdividing a sparse graph of logarithmic girth with high deletion cost is already present in Gy\H ori, Kostochka and \L uczak \cite{gkl}. Write $z=d/k$. For $z<64^{16}$ take a cycle of length $k+1$ with negative sign product. Every set of at most $k$ edges is a forest, while the failed fraction with uniform weights is at least $1/(k+1)\ge 3\tau/[4(1+16\log 64)]$.

For $z\ge64^{16}$ put $n=\lfloor\sqrt z\rfloor$ and $g=\lfloor\log n/(2\log64)\rfloor\ge4$. There is a graph on $n$ vertices with $16n\le M\le64n$ edges, girth at least $g$, and edge signs for which every vertex signing violates at least $M/8$ edges. To see this, draw each edge independently with probability $64/n$. The edge count has mean $32(n-1)$ and variance at most $32n$. The probability it lies outside $[24n,64n]$ is at most $32n/(8n-32)^2$. The expected count of cycles shorter than $g$ is at most $\sum_{j=3}^{g-1}64^j/(2j)\le\sqrt n$. We can therefore remove one edge per short cycle with at most $n$ deletions. Independent fair signs now work with positive probability by the union bound $2^n\exp[-2(3/8)^2M]<1$.

Replace every edge by a path of length $q=\lceil(k+1)/g\rceil$, using fresh internal vertices and preserving the edge sign product along the path. The graph has girth greater than $k$ and uses $n+M(q-1)\le65nk\le d$ vertices. Every violated original edge forces a violation somewhere along its path. Lemma~\ref{lem:incidence} therefore forces failed fraction at least $1/(8q)$. Since $\log n\ge\log(ez)/4$ and $g\ge\log n/(4\log64)$, we have $q\le1+89/\tau$, whence $1/(8q)\ge\tau/3000$. This gives coverage at most $e^{-\tau/3000}$.

\subsection{Exponentially small coverage}

The preceding graph examples cannot drive coverage below $1/2$ since a random vertex signing satisfies half the edges in expectation. We instead give each row many incidences. Two constraints compete. Sparse intersections keep local systems consistent and limit the contribution of off-diagonal coordinates. A large number of rows relative to the ground set defeats even diagonals chosen after seeing all of the signs.

Suppose $\tau\ge256$ and set
\[
 m=\lfloor d/4\rfloor,\qquad
 n=\lceil m e^{-\tau/8}\rceil,\qquad r=\lfloor\tau\rfloor .
\]
Here $d=k e^{k\tau-1}$, so $r\le m e^{-\tau/8}\le n\le2m e^{-\tau/8}\le d$. Draw $m$ independent uniform $r$-subsets of $[n]$. A Berge cycle of length $j$ uses $j$ distinct supports by index and $j$ distinct ground vertices, with each support containing two prescribed consecutive vertices in cyclic order. Length two means a double intersection. The expected number of such cycles of lengths two through $k$ is at most
\[
 \sum_{j=2}^k m^j n^j\left(\frac{r(r-1)}{n(n-1)}\right)^j
 \le\sum_{j=2}^k(2m r^2/n)^j\le 2 e^{k\tau/4}<m/2 .
\]
We used $\log 2+2\log\tau\le\tau/8$. Delete one support per short cycle in a suitable realization to leave $M\ge m/2$ supports. No two ground vertices now occur together twice. In any set of at most $k$ rows the bipartite incidence graph is a forest, since a simple incidence cycle would yield a forbidden Berge cycle.

For each retained support $A_i$ take $x_i=\mathbf{1}_{A_i}/\sqrt r$ and $y_i(u)=\xi_{iu}/\sqrt r$ on $A_i$, zero elsewhere. The signs $\xi_{iu}$ are independent fair bits on \emph{incidences}. On a forest, label the nodes on both sides by signs whose product on each incidence is $\xi_{iu}$. Using ground labels as a diagonal transformation and row labels as row flips gives an exact local fit.

Compress a candidate contraction to the $n$ ground coordinates, obtaining a contraction $B$. Split its score as
\[
 y_i^\T T x_i=D_i+R_i,\qquad
 D_i=\frac1r\sum_{u\in A_i}\xi_{iu}B_{uu},\qquad
 R_i=\frac1r\sum_{\substack{u,v\in A_i\\u\ne v}}\xi_{iu}B_{uv}.
\]
Cauchy--Schwarz and the unique occurrence of each ordered pair give
\[
 \sum_i R_i^2\le\sum_i\sum_{\substack{u,v\in A_i\\u\ne v}}B_{uv}^2\le\|B\|_F^2\le n.
\]
At most $n/(.15)^2$ rows have $|R_i|>.15$. On every other successful row the diagonal must score at least $h-.15$ in absolute value.

Use the mesh-$1/4$ grid of size $9^n$ in the diagonal cube $[-1,1]^n$. Approximating a diagonal in maximum norm to within $1/4$ loses at most $1/4$ per score, leaving more than $.45$ on those rows. For a fixed grid point the events of reaching $.45$ in absolute value are independent across rows, each of probability at most $2\exp(-.45^2 r/2)\le e^{-.09\tau}$ by Hoeffding's inequality. Put $b=e^{-.04\tau}$. By the binomial upper tail bound and a union bound the probability that any grid point reaches the cutoff on at least $M b$ rows is at most
\[
 9^n\exp[-M b(.05\tau-1)]<1 .
\]
Indeed $n/M\le4e^{-\tau/8}$ and $4\log9\,e^{-(1/8-.04)\tau}<.05\tau-1$. Fix a successful choice of signs. Uniformly over the entire contraction ball, the covered fraction is at most
\[
 b+\frac{n}{M(.15)^2}\le e^{-.04\tau}+178e^{-\tau/8}\le e^{-.02\tau}.
\]
This proves the upper bound in the second regime.

\begin{corollary}[Every fixed positive score in the large-$\tau$ regime]\label{cor:allh}
For each fixed $0<h\le1$ there are constants $T_h,c_h>0$ such that
$F_h(d,k)\le e^{-c_h\tau}$ whenever $3\le k<d$ and $\tau\ge T_h$.
\end{corollary}
\begin{proof}
Keep the same incidence construction. At most $9n/h^2$ rows have $|R_i|>h/3$. A diagonal net in maximum norm of radius $h/3$ with at most $(1+6/h)^n$ points leaves a cutoff of $h/3$ for every other successful row. For fixed net point the per-row probability is at most $2\exp(-rh^2/18)\le e^{-h^2\tau/40}$ for sufficiently large $\tau$ depending on $h$. Put $b=e^{-h^2\tau/80}$. The probability any net point attains that cutoff on at least $Mb$ rows is at most
\[
 \exp\{n\log(1+6/h)-Mb(h^2\tau/80-1)\}<1
\]
for sufficiently large $\tau$, since $n/M\le4e^{-\tau/8}$. The covered fraction is at most $b+36h^{-2}e^{-\tau/8}\le e^{-h^2\tau/160}$ after another increase of $T_h$. The restriction $h>\sqrt3/2$ in the all-regime result entered through the incident-edge calculation alone.
\end{proof}

\subsection{Identical marginal catalogues}

For $k\le d/4$ use the example in dimension $D=\lfloor d/2\rfloor$. In two orthogonal copies with injections $J_1,J_2$ replace each row by two rows of half weight,
\[
 (J_1 x_i,J_2 y_i),\qquad (J_2 y_i,J_1 x_i).
\]
This gives identical marginals. For any at most $k$ rows a local orthogonal fit $U$ on the original indices gives a block exchange with maps $U,U^\T$ and identity on any leftover coordinates. Conversely any ambient contraction gives two contractions $J_2^\T T J_1$ and $(J_1^\T T J_2)^\T$ scoring the original pairs. Both obey the previous bound. Since $\log(eD/k)\ge\tfrac12\log(ed/k)$, the claimed rate holds with $c=1/6000$ and $C=384$ throughout. This completes Theorem~\ref{th:line}.

\section{Interpretation and limits}
A small fitted batch loss can reflect the freedom to choose a new orthogonal map on every batch. The appropriate remedy depends on the question. For a finite catalogue with accessible rows, compute its global optimum directly. Use the resampling curve to measure how much fresh fitting would hide. For a population reached through independent batches, a bound on the mean optimized cost can be inverted as in Section~\ref{sec:inversecert}. An individual empirical maximum cannot generally certify unseen leverage or residual tails. When the input consists of lines, first test reliable parity constraints. Without compatible signs even a perfect local score may say very little about the global orientation.

Several sharp questions remain. At $k=d+1$ the worst linear constant lies between orders $d^{1/4}$ and $d^{1/2}$. The small-error limit at $d$ does not settle all joint limits in dimension and error. The noisy projector theorem is a sufficient condition and leaves the converse open above its noise scale. The absolute moment bound takes a worst case over dimensions and batch sizes. A different question is how many smooth measurements chosen after seeing the marginals are needed to estimate the relative curve. The companion paper~\cite{refitting} studies adaptive scalar measurements for unconstrained least squares with the input law disclosed. Its positive-operator representation does not automatically extend to the orthogonal problem. Finally, the finite encoder experiment quantifies geometry on a specific catalogue. It cannot certify a downstream task or the tail behavior of a new corpus.

\end{document}